\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{placeins}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The quadratic term of the Katz measure and the p-adic BSD quotient for rank-two CM elliptic curves over Q},
  pdfauthor={Jannik Wappler},
  pdfsubject={The p-adic BSD quotient for maximal and non-maximal CM orders}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Sha}{\operatorname{Sha}}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\Gal}{\operatorname{Gal}}

\title{The quadratic term of the Katz measure and the $p$-adic BSD quotient for rank-two CM elliptic curves over $\mathbf Q$}
\author{Jannik Wappler}
\date{\today}
\begin{document}
\maketitle
\begin{abstract}
Let $E/\mathbf Q$ have rank two and complex multiplication. At a good
split prime $p\ge5$ we identify the quadratic term of the central
two-variable Katz measure for maximal CM orders of class number one
with a pencil of cyclotomic and anticyclotomic heights. The weight-two
reduced-theta correction changes the cyclotomic matrix by a rank-one
term and cancels in the alternating entry. An explicit isogeny formula
transports the pencil and the normalized $p$-adic BSD quotient to the
four non-maximal orders over $\mathbf Q$, of discriminants
$-12,-16,-27,-28$, using the maximal partner's measure. A corollary of
the ordinary CM main conjecture and control gives rank two and finite
primary Tate--Shafarevich group from two independent rational points
and a nonzero cyclotomic quadratic coefficient. We give bounds for
recovery from critical Hecke values, including in degenerate directions.
The survey records 58 curve--prime pairs modulo $p^3$ and marks the
19 comparisons reproduced independently.
\end{abstract}

\section{Introduction}

Calonge Fabregat gives the quadratic Katz pencil for $K=\mathbf Q(i)$
using a leading-term theorem of Perrin--Riou \cite[Theorem~V.17]{PR}, and recovers the
$p$-adic BSD quotient from higher-weight central values. He explicitly
isolates the replacement of Weierstrass sigma by reduced theta in other
fields \cite[Theorems~3.5 and 3.7 and \S9.2(2)]{Calonge}.
Banwait establishes the cyclotomic comparison and the bracket of three
critical values throughout the class-number-one setting
\cite[Lemma~3.5, Lemma~6.5 and Corollaries~6.8--6.9]{Banwait}.
Here we identify the full quadratic term in those normalizations. The
analytic comparison is made on the full two-variable branch, so that
the two projected height coefficients have one common scalar. The
arithmetic comparison uses the universal Bockstein of the minimal
augmentation complex, and the local height is fixed by an isogeny
identity for the reduced theta function. For $D_K=-4$ the formula gives
the sign and factor of Calonge Fabregat's Gaussian pencil.

Two recent preprints concern the BSD formula for CM elliptic curves
of analytic rank one \cite{CMRankOne} and the $p$-primary
Tate--Shafarevich groups of the rank-two Gaussian curve
$y^2=x^3+39x$ for primes $p<30000$ \cite{Gaussian39}.
These scope descriptions are based on the preprint titles.

The rational theorem allows a larger ground Selmer group, in which
case the quadratic term vanishes. The order bound precedes the height
calculation. This gives a rank and finiteness corollary from two
independent rational points and a nonzero cyclotomic quadratic
coefficient, also obtainable by ordinary cyclotomic control and the CM
main conjecture. The isogeny formula covers the non-maximal orders
over $\mathbf Q$ and records the changes in the height lattice, periods
and reduced theta function. The recovery theorems separate the precision
available from moments from the loss in dividing by a height
coefficient. The bounds are tested in the indicated integral-series
model, and the real quotient comparisons use rigorous intervals at
finite precision.

\section{Setup and reduced theta}\label{sec:setup}

Let $K$ be imaginary quadratic with discriminant $D_K$ and class number
one, and let $E/\mathbf Q$ have CM by $\mathcal O_K$. Write $p$ for a good
split prime at least five, with $p=\mathfrak p\mathfrak p^*$ as an ideal,
and fix the embedding $\iota$ at $\mathfrak p$. The CM ideal character
$\psi$ has conductor $\mathfrak f=(f_0)$. With $a_p$ the Frobenius
trace, put $\varpi=\psi(\mathfrak p)$ and $\alpha=\iota(\overline\varpi)$,
the unit root of $X^2-a_pX+p$. The other root $\iota(\varpi)$ has
valuation one. Write $e=p-1$, $\ell=\log_p(1+p)$ and let $W$ be the
completed ring of integers of the maximal unramified extension of
$\mathbf Q_p$. The periods $\Omega_E$ and $\Omega_\infty$ are the full
real N\'eron period and a generator of the complex N\'eron lattice
$\Lambda_\omega=\Omega_\infty\mathcal O_K$. We use the formal period
$\Omega_p\in W^\times$ from Banwait's normalization and put
$\omega_E=\Omega_E/\Omega_\infty$ \cite{Banwait,BK}.

Let $x,y$ be the two Tate characters, in arithmetic reciprocity.
Write $\mu_\psi$ for the bounded Katz measure with the central Tate
twist. Weight powers on $\mathbf Z_p$ are taken on the principal
units $\langle x\rangle,\langle y\rangle$. At integer exponents the
factor $e$ removes the Teichm\"uller part. The weight function and its
homogeneous term of degree two are
\[
 F(a,b)=\int x^{ea}y^{-eb}\,d\mu_\psi,\qquad F_2=[F]_2.
\]
The simultaneous inverse reciprocity convention changes both first
weight signs. The cyclotomic line is $(a,b)=(t,-t)$ because its
character is $(xy)^{et}$. In the variable $T=(1+p)^{s-1}-1$,
Banwait's comparison is
\begin{equation}\label{eq:cyc}
 F(t,-t)=L_p^{\mathrm{Katz}}((1+p)^{et}-1),\qquad
 L_p(E,T)=\frac{U(T)}{\iota(f_0\omega_E)\Omega_p}L_p^{\mathrm{Katz}}(T),
 \quad U(0)=1.
\end{equation}
Here $L_p(E,T)$ is the ordinary elliptic $p$-adic $L$-function for the
full real period \cite[Lemma~3.5]{Banwait}.

For the invariant differential $\omega$ on the long N\'eron model,
write $z$ for its invariant logarithmic coordinate. In short coordinates
$X=x_E+b_2/12=\wp_{\Lambda_\omega}(z)$ and
$Y=y_E+(a_1x_E+a_3)/2$, we have $dz=dX/(2Y)$. Subscripts on $x_E,y_E$
distinguish curve coordinates from Tate characters. Put
$A_\omega=\operatorname{area}(\mathbf C/\Lambda_\omega)/\pi$. The
Legendre relation gives the weight-two constant $s_2$ by
\[
 \zeta(z+\lambda)-\zeta(z)=s_2\lambda+\bar\lambda/A_\omega,
 \qquad \vartheta(z)=e^{-s_2z^2/2}\sigma_{\Lambda_\omega}(z).
\]
Then $-(\log\vartheta)''=x_E+b_2/12+s_2$ and $\vartheta'(0)=1$.

\begin{lemma}\label{lem:s2}
For nonreal $a\in\mathcal O_K$ of norm $n$,
\begin{equation}\label{eq:s2}
 (a^2-n)s_2=\sum_{Q\in\ker[a]\setminus\{O\}}X(Q).
\end{equation}
The constant $s_2$ is rational, and the ordinary unit-root complement
on the long model is spanned by the class of
$\bigl(x_E+b_2/12+s_2\bigr)\omega$.
\end{lemma}
\begin{proof}
The elliptic function $a^2\wp(az)-\sum_{u\in a^{-1}\Lambda_\omega/\Lambda_\omega}
\wp(z+u)$ has no poles and its value at zero after cancellation is
$-\sum_{Q\ne O}X(Q)$. Integrate and compare translations by a period.
The conjugate terms on translating $a\zeta(az)$ and on translating the
sum cancel because $a\bar a=n$. This gives \eqref{eq:s2}. The kernel
and invariants are defined over $K$, and the conjugation-stable rational
lattice gives a real $s_2$. Thus $s_2\in\mathbf Q$.
Translating differentials is trivial on de Rham cohomology, so this
same identity gives
\[
 a[a]^*[X\omega]=n[X\omega]-(a^2-n)s_2[\omega].
\]
As $[a]^*[\omega]=a[\omega]$, the class
$[X\omega]+s_2[\omega]$ is the other CM eigenline. The ordinary
unit-root splitting is CM-stable and complementary to the Hodge line,
so it is this eigenline. At a good split prime one may choose $a$ with
$p\nmid n$ and $v_p(a-\bar a)=0$, for example $a=t+\sqrt{D_K}$ with
$t$ avoiding the two prohibited residue classes. Then the kernel is
\'etale with nonidentity reductions away from its identity, and
\eqref{eq:s2} also proves $s_2\in\mathbf Z_p$. The norm-one CM
symmetries show $s_2=0$ for $D_K=-3,-4$.
\end{proof}

\subsection{Local normalization by an isogeny}

Let $\rho$ be an additive logarithm on a split local multiplicative
group, with unit restriction a scalar multiple of $\log_p$. For
$D_P=[P]-[O]$ write $\lambda(P)=h_\rho(D_P,D_P)$ for the local
Coleman--Gross symbol in the unit-root splitting. For overlapping
supports use the constant term of the Coleman primitive after removal
of its logarithmic singularity in a parameter normalized by
$\omega^{-1}$ \cite[\S2]{BesserArakelov}\cite[\S\S2--3]{BBLocal}%
\cite[\S2]{BBSigma}\cite[\S2A2 and Proposition~2.5]{Bianchi}.
The translation-invariant tangent field $\omega^{-1}$ is defined over
$K$. It fixes the constant term in the principal-divisor rule and
preserves bilinearity. The normalized reduced theta, as a convergent
germ on a sufficiently small formal disk, has the same log differential
as the ordinary sigma by Lemma~\ref{lem:s2}.

\begin{lemma}\label{lem:local}
On the punctured formal disk the regularized diagonal symbol is
$\lambda(P)=-2\rho(\vartheta(z(P)))$.
\end{lemma}
\begin{proof}
Bilinearity, symmetry and translation give
$2h_\rho(D_P,D_Q)=\lambda(P)+\lambda(Q)-\lambda(P-Q)$.
The function $x_E-x_E(Q)$ has divisor $D_Q+D_{-Q}$ and leading
coefficient one at $O$ in the chosen tangent. Applying its
principal-divisor rule gives the addition formula
\[
 \lambda(P+Q)+\lambda(P-Q)=2\lambda(P)+2\lambda(Q)
                         -2\rho(x_E(P)-x_E(Q)).
\]
The sigma addition formula gives the identical rule for
$-2\rho(\vartheta)$ because the quadratic exponential cancels.
Their continuous difference extends at zero, as one sees by taking
$Q\to O$ with $P$ fixed in the difference identity. The homogeneous
parallelogram law then gives $cz^2$ for that difference, by applying it
to integer multiples of a formal logarithm generator and using density.

Choose $a$ nonreal with $p\nmid n=N(a)$ and set $\phi=[a]$.
The kernel splits over a finite unramified extension. Use the local
character extended by the norm divided by its degree. Pullback of the
normalized third-kind differential preserves the CM-stable complement.
For the parameter at $R$, $z_{\phi R}\circ\phi=a z_R$. In particular
$d\phi(\omega^{-1}_R)=a\omega^{-1}_{\phi R}$, while the target tangent
pulls back to $a^{-1}\omega^{-1}_R$. The finite part of a primitive
with residue $r$ therefore increases by $r\rho(a)$ after pullback.
The two overlaps at $P$ and $O$ give $+2\rho(a)$, whence
$h_\rho(\phi^*D_{\phi P},D_P)=\lambda(\phi P)+2\rho(a)$.
Expanding $\phi^*D_{\phi P}=\sum_Q(D_{P+Q}-D_Q)$ using the addition
formula now gives
\begin{equation}\label{eq:local-dist}
 \lambda(\phi P)=n\lambda(P)-\sum_{Q\ne O}\rho(x_E(P)-x_E(Q))-2\rho(a).
\end{equation}
For reduced theta the multiplicative identity is
\[
 \frac{\vartheta(az)^2}{\vartheta(z)^{2n}}=
       a^2\prod_{Q\in\ker\phi\setminus\{O\}}(x_E(z)-x_E(Q)).
\]
Indeed the second logarithmic derivatives agree by elliptic
distribution and \eqref{eq:s2}. The ratio is even and its leading
coefficient at zero is one. This proves the identity of algebraic
formal Laurent series and gives \eqref{eq:local-dist} for
$-2\rho(\vartheta)$ as well. Subtraction gives
$(a^2-n)cz^2=0$. Nonreal $a$ gives $a^2\ne n$ as required.
\end{proof}

\section{The normalized quadratic pencil}\label{sec:pencil}

Put $\delta=\sqrt{D_K}$ and $r_0=\iota(\delta)$. Let $h_K^\pm$ be
the all-place ordinary heights for the two id\`ele logarithms
$\log_p x\pm\log_p y$. Use the doubled local diagonal convention
of Lemma~\ref{lem:local}. The plus height on rational points is twice
the height over $\mathbf Q$ by norm base change. For a basis $P_1,P_2$
of the rational Mordell--Weil lattice define
\[
 H_{ij}=\tfrac12 h_K^+(P_i,P_j),\qquad
 j_\delta=\tfrac12 h_K^-([\delta]P_1,P_2),\qquad
 A=\iota(f_0\omega_E)e^2(1-\alpha^{-1})^2.
\]
When $\det H\ne0$, the normalized quotient is
\[
 q_p=\frac{\ell^2[T^2]L_p(E,T)}{(1-\alpha^{-1})^2\det H}.
\]

\begin{theorem}\label{thm:pencil}
Suppose $\operatorname{rank}E(\mathbf Q)=2$ with the setup above.
The constant and linear terms of $F$ vanish. There is $C\in W[1/p]$
such that
\begin{equation}\label{eq:pencil}
 F_2(a,b)=C\left((a-b)^2\det H+(a+b)^2\frac{j_\delta^2}{D_K}\right).
\end{equation}
Write $r$ for the common dimension of the two ground rational CM
Selmer spaces. If $r>2$ then $F_2=0$ and one can take $C=0$. If $r=2$
one can take $C\ne0$ even when both determinant coefficients vanish.
If $\det H\ne0$, then $4C=A\Omega_p q_p$. These assertions are rational
also at anomalous primes, where $a_p\equiv1\pmod p$.
\end{theorem}

We prove the theorem by comparing the two analytic elements before
specialization, transferring characteristic ideals to one coefficient
field, and computing the linear part of the augmentation differential.
\subsection{Comparison on the full Katz branch}\label{sec:branch-comparison}

Write $\psi$ for the CM Hecke character of $E$ in the ideal convention,
$\psi^c(\mathfrak b)=\psi(\overline{\mathfrak b})$, and
$\varpi=\psi(\mathfrak p)$. Thus $\alpha=\overline{\varpi}$ under the
fixed embedding, $\alpha\varpi=p$, and $v_p(\varpi)=1$. Put
$\Lambda_\omega=\Omega_\infty\mathcal O_K$ for the complex lattice of
the chosen N\'eron differential. Write $x=\psi_{\mathfrak p}$ and
$y=\psi_{\mathfrak p^*}$ for the two Tate characters. We use arithmetic
Frobenius for these characters.

\begin{lemma}\label{lem:common-katz-branch}
In the rational augmentation completion, the central Katz measure in
$F(a,b)=\int x^{ea}y^{-eb}\,d\mu_\psi$ and the conjugate of the
starred Agboola--Howard measure differ by a single unit. The weight
coordinates on both sides are $\log_p x$ and $\log_p y$, with a
simultaneous inversion when converting reciprocity conventions.
\end{lemma}

\begin{proof}
\emph{Ray groups and the local norm.}
For $\mathfrak m=\mathfrak f(\mathfrak p^*)^n$, $n\geq 1$, set
$G_{\mathfrak m}=\operatorname{Gal}(K(\mathfrak m)/K)$. Restriction
and $x$ give product coordinates $(\sigma,x)$ on the ray group at
$\mathfrak m\mathfrak p^\infty$. Indeed, a unit $u\equiv 1\pmod{
\mathfrak f}$ satisfies $1=\psi((u))=u$. Thus the ray class sequence
identifies the relative inertia with all of $\mathbf Z_p^\times$ via
$x$. Every $\sigma\in G_{\mathfrak m}$ has a unique lift with $x=1$.
The layer at $\mathfrak p$ is obtained by adjoining primitive
$[\varpi^k]$-division parameters $S_k$ to the unramified completion
of $K(\mathfrak m)$ there. Relative inertia acts faithfully on those
parameters and the degrees agree. Principal inertia at each split
place gives the corresponding Tate logarithm, while the other Tate
character is unramified there. In particular every finite character
$\xi$ of the second free pro-$p$ coordinate factors through some
$G_{\mathfrak m}$. It is trivial on the inertia at $\mathfrak f$,
whose image is torsion.

The local map starts with any norm-compatible sequence of units.
Let $B$ be the ring of integers of a finite unramified
completion at the $\mathfrak m$ layer and let $\Phi$ be its coefficient
Frobenius. The norm operator $\mathcal N$ on the formal group is
specified by
\[
 (\mathcal N g)([\varpi]S)=\prod_{z\in E[\varpi]}g(S+_E z).
\]
It is the determinant norm for the finite free extension defined by
$[\varpi]S$. Reduction sends $S$ to $S^p$, so $\mathcal N$ is
coefficient Frobenius modulo $p$ and the trace is zero modulo $p$.
Consequently $\Phi^{-1}\mathcal N$ raises the congruence of a quotient
of two units from $1\pmod{p^j}$ to $1\pmod{p^{j+1}}$ for $j\geq1$.
This follows by expanding the determinant of multiplication by
$1+p^j b$, whose linear term is $p^j\operatorname{Tr}(b)$ and whose
higher terms are in $p^{2j}B[[S]]$.

Extend $\Phi$ here by fixing the $S_k$. If $u_k$ is a local
norm-compatible sequence, lift $\Phi^m u_m$ to a unit
$g_m\in B[[S]]^\times$ evaluated at $S_m$. Such lifts exist because
$S_m$ generates the totally ramified extension's ring of integers
over $B$. Iterating $\Phi^{-1}\mathcal N$ exactly $m-k$ times and
evaluating at $S_k$ gives $\Phi^k u_k$. Taking a convergent subsequence
of the iterates of order $\lfloor m/2\rfloor$ in the compact
$(p,S)$-adic unit series ring gives a series $g$ with
$\mathcal N g=\Phi g$ and $g^{\Phi^{-k}}(S_k)=u_k$. Here the
contraction gives the same evaluation after the remaining $m-k-\lfloor
m/2\rfloor$ iterates. The norm is continuous for the adic topology
because it is a norm of a finite free algebra. Uniqueness follows
from Weierstrass preparation over the unramified discrete valuation
ring since a nonzero integral series has finitely many zeros in the
open unit disk. In particular the construction is multiplicative in
the unit sequence.

Choose a formal isomorphism $\nu:\widehat{\mathbf G}_m\to\widehat E$
over the completed unramified coefficient ring with
$\nu^*\omega=\Omega'_p\,dT/(1+T)$. For this relation extend coefficient
Frobenius by fixing the cyclotomic roots. The Weil pairing, with
Frobenius eigenvalue $\alpha$ on the \'etale Tate line, gives
$\nu^\Phi=[\alpha^{-1}]\nu$. Hence
$\nu^\Phi((1+T)^p-1)=[\varpi]\nu(T)$. The two choices of lift of
Frobenius agree on the unramified coefficients. Writing
$g^\nu=g\circ\nu$, the series
\[
 \mathcal D(g^\nu)=\log(g^\nu(T))-
       p^{-1}\log\bigl((g^\nu)^\Phi((1+T)^p-1)\bigr)
\]
is integral since the quotient inside the combined logarithm is
$1\pmod p$. Its average under the $p$ multiplicative torsion
translations is zero by the norm relation. It is therefore the Amice
transform of a measure supported on $\mathbf Z_p^\times$.
Use the $x=1$ lifts to form the semilocal sum
$\sum_{\sigma\in G_{\mathfrak m}}[\sigma]^{-1}\mathcal D(g_\sigma^\nu)$.
The lift of $\tau\in G_{\mathfrak m}$ changes $g_\sigma$ to
$g_{\sigma\tau}$, and a relative inertia element of character value
$u$ changes $g_\sigma$ to $g_\sigma\circ [u]$ on the formal group.
Thus the sum is equivariant for both group factors. Unramified norms
multiply the series over the lifts of $\sigma$, and the logarithm
turns those products into sums. This proves compatibility in
$\mathfrak m$ and gives a map on the two-variable semilocal units.

The isomorphism of Yager and de Shalit, in
\cite[Theorem~2.2.1]{AH} (see \cite{Yager,deShalit}), identifies the
semilocal module with the ideal generated by the smoothing elements
$[\sigma_{\mathfrak a}]-N\mathfrak a$. Central twisting by $x$, projection
to the free pro-$p$ quotient, and rational completion make this a
free rank-one module. A nontrivial auxiliary ideal gives a nonzero
augmentation $\psi(\mathfrak a)-N\mathfrak a$ because
$|\psi(\mathfrak a)|=(N\mathfrak a)^{1/2}$. Projecting after the twist
selects the central character on the finite ray part. This argument
allows finite ray parts of order divisible by $p$.

The map just constructed is multiplication by a unit relative to
that fixed isomorphism. To check its constant, take the norm-fixed
series $g\equiv 1+S\pmod p$ over $\mathbf Z_p$ obtained by iterating
$\mathcal N$ on $1+S$. At a chosen finite $\mathfrak m$ use the sequence
$g(S_k)$ at all components in the embeddings specified by the $x=1$
lifts. This sequence lifts to the full semilocal tower. For any
finite rectangle of the level indices, lift at its top using the
surjectivity of unramified norms on principal units and take norms
to the lower levels. Compactness gives a single simultaneous lift.
Evaluation at the central character of the resulting map factors
through the chosen finite layer and is
\[
 |G_{\mathfrak m}|(1-\alpha^{-1})\Omega'_p\,g'(0)/g(0)\ne 0.
\]
The logarithmic derivative is a unit, and $\alpha\ne1$ by its complex
absolute value. This nonzero constant suffices in rational
augmentation, including at anomalous primes.

\emph{Interpolation with finite characters.}
We evaluate the map on the elliptic units of \cite[\S2.2]{AH}.
Let $\mathfrak a$ be prime to $6\mathfrak f p$, let
$a_0=\psi(\mathfrak a)$, and let $Z(z)=\zeta_{\Lambda_\omega}(z)-
s_2z-\bar z/A_{\Lambda_\omega}$ where
$A_{\Lambda_\omega}=\operatorname{area}(\mathbf C/\Lambda_\omega)/
\pi$. The quasiperiod formula makes $Z$ periodic. The elliptic-unit
function of \cite[\S2.2]{AH} satisfies
\[
 \partial_z\log\Theta(z;\Lambda_\omega,\mathfrak a)
     =-12\bigl(a_0 Z(a_0z)-N\mathfrak a\, Z(z)\bigr).
\]
This follows from the poles of order $12$ at the nonzero
$\mathfrak a$-division points and the zero of order
$12(N\mathfrak a-1)$ at the origin. The antiholomorphic terms
cancel as $a_0\bar a_0=N\mathfrak a$, and the difference of the two
sides is entire, elliptic and odd.

Write $\mathfrak m=(\mu)$ and $P=\Omega_\infty/\mu$ modulo
$\Lambda_\omega$. CM reciprocity gives
$P^{\sigma_{\mathfrak b}}=[\psi(\mathfrak b)]P$. The local series
for the $\sigma$ component is
$\Theta(P^\sigma+[\mu^{-1}]\nu(T);\Lambda_\omega,\mathfrak a)$.
Indeed the \'etale component of $\Omega_\infty/(\mu\varpi^k)$ is
$[\varpi^{-k}]P$ and its formal component is $[\mu^{-1}]S_k$,
where $S_k$ represents $\Omega_\infty/\varpi^k$. Coefficient
Frobenius acts as $[\varpi]$ on the \'etale part. Choose the compatible
cyclotomic roots so that $[\alpha^k]\nu(\zeta_{p^k}-1)=S_k$.
The relation $\nu^\Phi=[\alpha^{-1}]\nu$ now gives the
Frobenius-corrected evaluation above. The series is a unit because
the reduction of $P^\sigma$ is nonzero \'etale torsion of conductor
$\mathfrak m$ and is disjoint from the auxiliary torsion. Scaling the
lattice and the argument together gives the elliptic unit at
$\mathfrak m\mathfrak p^k$. Passing from the diagonal elliptic-unit
system to these two indices uses norms in the primes already
present in the conductor, so introduces no Euler factor.

Take $r>2$, $r\equiv1\pmod{p-1}$, and set $\phi=\psi^r\xi$ in the
ideal convention. Its tame conductor is exactly $\mathfrak f$,
since the unit part of $\psi$ takes values in the CM roots of unity,
whose order divides $p-1$, and $\xi$ is trivial on tame inertia.
It is unramified at $\mathfrak p$. The $r$-th derivative in
$\log(1+T)$ against $[\sigma]^{-1}$ yields the lattice sum with
weight $\xi(\sigma)^{-1}$. The coefficient Frobenius reindexes the
sum by $\sigma_{\mathfrak p}$ and changes the period by
$\alpha^{-1}$. Its contribution to the depletion factor is
$p^{r-1}\alpha^{-r}\xi(\sigma_{\mathfrak p})=\phi(\mathfrak p)/p$.
Reindexing the first term of the elliptic-unit derivative by
$\sigma_{\mathfrak a}$ contributes $\phi(\mathfrak a)$ to the
smoothing factor. After $r-1$ further derivatives of $Z$, its
linear terms disappear and
\[
 \sum_{\sigma\in G_{\mathfrak m}}\xi(\sigma)^{-1}
          \partial_z^{r-1} Z(P^\sigma)
    =(r-1)!\left(\frac{\mu}{\Omega_\infty}\right)^r
                      L_{\mathfrak m}(\phi^{-1},0).
\]
In fact the contribution from a representative $\mathfrak b_\sigma$
is the sum of $a^{-r}$ over
$a\equiv\psi(\mathfrak b_\sigma)\pmod{\mathfrak m}$. The sum converges
absolutely, and its derivative sign is $+1$ since $r$ is odd. Each
integral ideal in the class has exactly one such generator, equal
to its $\psi$-value. Uniqueness uses the unit criterion in the ray
sequence. This also determines the dependence on $\xi$.
The formal derivatives supply $(\Omega'_p/\mu)^r$. Dividing by the
smoothing factor gives the value
\begin{equation}\label{eq:finite-katz-value}
 -12(\Omega'_p/\Omega_\infty)^r(r-1)!
      (1-\phi(\mathfrak p)/p)L_{\mathfrak m}(\phi^{-1},0).
\end{equation}

Castella uses geometric reciprocity, writing
$\chi((\operatorname{Art}^{\rm geo}\mathfrak b)^{-1})
=\iota(\chi(\mathfrak b))$. Thus the two evaluators are related by
simultaneous inversion. At $\chi=\phi^{-1}$ in the idelic convention,
\cite[Theorem~2.1.1]{Castella} gives the same expression as
\eqref{eq:finite-katz-value} up to $-12$ and the choice of period
bases. The idelic infinity type is $(r,0)$. The unramified epsilon
factor at $\mathfrak p$ is $1$, the $L(0,\chi_{\mathfrak p})$ factor
restores the removed $\mathfrak p$ factor, and
$L(1,\chi_{\mathfrak p}^{-1})^{-1}$ gives $1-\phi(\mathfrak p)/p$.
Both series omit the factor at $\mathfrak p^*$ whether or not $\xi$
is ramified there. In particular the residual multiplier is $-12 R^r$
for a period-base ratio $R$ independent of $\xi$. The complex period
ratio is interpreted using algebraic changes of differential and
period generator between the CM curves, which are isomorphic over
$\overline{\mathbf Q}$. Thus the ratio including the $p$-periods is
in the coefficient field after the indicated finite extension.

At $\xi=1$ and $r=1+(p-1)p^n$, $n\geq1$, absolute convergence gives
a nonzero complex value and nonzero Euler factors. The valuations of
the two analytic evaluations are $O(n)$ as $n\to\infty$ by their
first nonzero Taylor terms at weight $1$. Their difference is
$v_p(12)+rv_p(R)$, so $v_p(R)=0$. Restrict $r-1$ to a fixed
multiple that kills the residue of $R$ and permits the $p$-adic
exponential. Then $R^r$ interpolates one unit on a weight disk
about $1$. For each finite character of the second coordinate,
analytic uniqueness in the first weight yields equality on the
same disk. For each fixed first weight in that disk, finite Fourier
inversion in the second coordinate recovers the bounded measure
there. This proves an equality of two-variable germs with one
unit multiplier.

\emph{The central measure used in the pencil.}
We finally compare Castella with the Bannai--Kobayashi measure
in the normalization of \cite[Proposition~5.2 and Lemma~6.5]{Banwait},
where the theta interpolation uses \cite{BK}. Take
$\phi=\psi^{k+1}(\psi^c)^{-l}$, $w=k+l+1$, and again
$\chi=\phi^{-1}$. For $k\geq l\geq0$ the idelic type $(k+1,-l)$ is
in Castella's interpolation cone with parameters $(k+1-l,l)$.
At $k,l$ divisible by $p-1$ the finite part is the central one.
The two values of $\chi$ at the split primes are
$p^l/\varpi^w$ and $\varpi^w/p^{k+1}$, respectively. Both
normalizations give
\[
 (1-\varpi^w/p^{l+1})(1-\varpi^w/p^{k+1})
       L_{\mathfrak f}((\psi^c)^w,k+1).
\]
In Banwait's formula the conductor norms cancel and the
archimedean factor is $k!(2\pi/\sqrt{|D_K|})^l$. In Castella's
formula the gamma factor is $\Gamma(k+1-l+l)=k!$ and the period
power is $k+1-l+2l=w$. Restricting to $4\mid l$ removes the phase
of the square root of the discriminant. The remaining ratio is a
fixed period base to the power $w$. Its valuation is zero by the
same growth argument with $l=0$. On a fixed exponent mesh killing
the residue and permitting the exponential, the classical cone is
dense in a product weight disk about the central point. One can
prescribe the two congruences independently and then increase $k$
by a common positive multiple. This gives equality of the central
germs up to a single unit. After dividing the arithmetic avatars
by their central character, the moments are those of $x^k y^{-l}$,
as required.

Complex conjugation interchanges the two untwisted measures
by \cite[Remark~2.1.3]{AH}. It also interchanges the central Tate
twists, since
$\psi(\overline{\mathfrak b})=\overline{\psi(\mathfrak b)}$.
It fixes the cyclotomic coordinate and changes the sign of the
anticyclotomic coordinate. The comparison with the starred measure
uses this conjugation together with the simultaneous inversion
already described.
\end{proof}
\subsection{Coefficient field and characteristic divisors}\label{sec:characteristic}

Let \(W=\widehat{\mathcal O_{\mathbf Q_p^{\rm ur}}}\) and
\(R=W[1/p]\). Fix the two normalized period-base ratios
\(r_{AC}\), \(r_{BC}\) used in the comparisons through Castella's
measure. Their formal period factors belong to \(R\) and their
remaining factors come from algebraic changes of differential and
conductor constants. We work in the finite extension
\(L=R(r_{AC},r_{BC},\iota_{\mathfrak p}(f_0\omega_E))\) inside
\(\mathbf C_p\). Finite-order characters used as interpolation points
can be evaluated in \(\mathbf C_p\).

For augmentation parameters \(u,v\) write
\(S=W[[u,v]]\) and \(B=(S[1/p])_{(u,v)}\). The completed
augmentation ring is
\[
 A_L=\widehat B\otimes_R L=L[[u,v]],\qquad
 \widehat B=R[[u,v]].
\]
Indeed the successive augmentation quotients of \(B\) are
\(R[u,v]/(u,v)^n\), and tensoring with the finite-dimensional
\(R\)-space \(L\) commutes with the inverse limit. The completed
coefficient extension from \(\mathbf Z_p[[u,v]]\) to \(S\) is flat
by the local flatness criterion for the regular sequence \(p,u,v\).
Localization and completion are flat. The complete Noetherian
local ring \(S\) and its localization \(B\) are excellent
\cite[IV$_2$, 7.8.3]{EGA}, so the completion also has geometrically
regular formal fibres. The final scalar extension is finite free.

To see explicitly how characteristic ideals pass through this
chain, let \(Q\) be a height-one prime after a flat step and \(P\)
its contraction. Going-down gives \(\operatorname{ht}P\le1\).
A torsion module contributes zero if \(P=0\). Otherwise both
localized rings are DVRs, and extension multiplies the length
at \(P\) by \(v_Q(\varpi_P)\), where \(\varpi_P\) is a
uniformizer at \(P\). This is exactly the multiplicity for the
extended characteristic divisor.

Agboola--Howard \cite[Theorem~2.4.7, p.~1029]{AH}, using Rubin \cite{Rubin}, identifies the characteristic
divisor of the ordinary opposite Selmer dual with that of the
semilocal quotient by localized elliptic units. Proposition 2.3.4(1)
identifies the latter, over \(S[1/p]\), with
\(J/F_{\rm AH}J\), where \(J\) is the nonzero smoothing ideal and
\(F_{\rm AH}\) is the central measure in their starred convention.
At height one the ideal \(J\) is principal and cancels in the
DVR length. Thus the characteristic ideal is \((F_{\rm AH})\)
over \(S[1/p]\), and the preceding transfer gives the same
generator in \(A_L\). This is the rational version of the Coleman
comparison and applies also when the tame ray degree is divisible
by \(p\). The branch comparison transports the generator to the
central Katz element up to one augmentation unit. If the height
pencil is nonzero, the common scalar belongs to \(R\) by taking
the ratio at one nonzero coefficient. The height pencil is defined
over \(\mathbf Q_p\) and the normalized Katz term is defined over
\(R\).

\subsection{The augmentation presentation}\label{sec:augmentation}

Let $K_\infty$ be the composite of the cyclotomic and anticyclotomic
$\mathbf Z_p$-extensions of $K$ and put
$\Gamma=\Gal(K_\infty/K)$, $\Lambda_I=\mathbf Z_p[[\Gamma]]$.
Let $T_{\mathfrak p}$ and $T_{\mathfrak p^*}$ be the two integral
CM lines, with $V=T_{\mathfrak p}[1/p]$ and
$V^*=T_{\mathfrak p^*}[1/p]=V^\vee(1)$. In this subsection $W_V$ and
$W_{V^*}$ denote the respective discrete quotients by the lattices.
Take the finite ramification set to consist of the places dividing
$p\mathfrak f$ and the infinite places. The compact fibre $C_{\Lambda_I}$
is the cone, shifted by $-1$, from the global cochains of
$T_{\mathfrak p}\widehat\otimes\Lambda_I$ with inverse tautological
Galois action to the local cochains over $\mathfrak p^*$. Thus the
compact condition is full at $\mathfrak p$ and strict at
$\mathfrak p^*$. Write $X^*$ for the dual of the true opposite-line
Selmer group at $K_\infty$.

We first check uniformity away from $p$. At a finite place above
$\mathfrak f$ the CM inertia characters are nontrivial. Their image
is finite by potential good reduction, and they are inverse to each
other since the cyclotomic determinant is unramified there. Their
roots of unity lie in $\mathbf Q_p^\times$
because $p$ splits, so have order prime to $p$. This action is the same
at every layer because $K_\infty/K$ is unramified away from $p$.
If the character is nontrivial on wild inertia, its invariants on
both the lattice and the discrete quotient vanish and its higher
$p$-cohomology vanishes because wild inertia is pro-$\ell$ at residue
characteristic $\ell\ne p$. Otherwise the same argument applies to
the prime-to-$p$ part of tame inertia. In both cases the nontrivial
root of unity minus one is a $p$-adic unit. Inflation--restriction
then gives zero local cohomology on both CM lines at these places,
uniformly in the tower. Outside $p\mathfrak f$ the unramified
conditions are built into the choice of global cochains.

At primes above $p$, the ordinary rational conditions at finite layers
are full on the connected constituent and zero on the \'etale
constituent \cite[Lemmas~1.1.2--1.1.5 and Proposition~1.1.7]{AH}.
At a layer $F$, let $S'_F$ denote the enlarged opposite discrete
Selmer group with full $H^1$ at its connected place and the other
true conditions. Compact-support Poitou--Tate gives an injection
$(S'_F)^\vee\hookrightarrow H^2(C_F)$ with cokernel inside the
omitted local compact $H^2$ groups. The map $(S'_F)^\vee\to X^*(F)$
is surjective. Its new local kernel is a quotient of the dual of
$H^1(F_w,W_{V^*})/H^1(F_w,W_{V^*})_{\rm div}$ at the connected
place $w\mid\mathfrak p^*$. In the coefficient sequence the image
of $H^1(F_w,V^*)$ is divisible and the quotient is finite, identified
with $H^2(F_w,T_{\mathfrak p^*})$ because rational $H^2$ vanishes.
Local duality identifies this potential kernel with a quotient of
semilocal $H^0(F_w,W_V)$ above $\mathfrak p^*$. The possible
cokernel at the omitted place $\mathfrak p$ is a submodule of
semilocal $H^0(F_w,W_{V^*})^\vee$. The duals use the contragredient
deck action \cite[Remark~1.1.8]{AH}.

Let $\gamma_{\mathfrak q}$ be the image in $\Gamma$ of a local
arithmetic Frobenius lift in the decomposition group at $\mathfrak q$.
The displayed potential kernel is killed by $\gamma_{\mathfrak p^*}-\alpha$
and the potential cokernel by $\gamma_{\mathfrak p}-\alpha^{-1}$.
Indeed the relevant \'etale line is unramified and has Frobenius
$\alpha$, and dualizing gives $\alpha^{-1}$. Since $\Gamma$ is
abelian, the annihilators work simultaneously at all primes of a
layer above the same place. They have nonzero augmentation because
$|\alpha|_{\mathbf C}=\sqrt p$. Shapiro identifies quotient maps
on the tautological coefficients with corestriction and makes
these finite-layer comparisons compatible. The inverse systems
of finite-layer cohomology and comparison groups are compact,
so inverse limits preserve the exact sequences. At the rational
augmentation both Frobenius-annihilated modules vanish. This proves
\begin{equation}\label{eq:localselect}
 H^2(C_{\Lambda_I})\otimes_{\Lambda_I}A_L
     \simeq X^*\otimes_{\Lambda_I}A_L.
\end{equation}

The fibre is perfect and its ground reduction is derived base change.
For clarity, the free Iwasawa coefficient module is derived complete,
and the projection formula for its finite quotient follows by applying
cochains to a finite free resolution of that quotient. The same holds
for the cone and all finite quotients of the maximal ideal. The
residual local and global complexes have bounded finite cohomology
by finite-coefficient cohomological dimension and finiteness.
Derived Nakayama then gives a bounded finite free model, lifting
residual generators successively and taking cones. A derived-complete
residual-zero remainder is zero. The augmentation and its first-order
quotient are therefore derived base changes of the same perfect
complex. Rational ground cohomology lies in degrees $1,2$ and is
$\Sel_f(K,V)$ and $\Sel_f(K,V^*)^\vee$, by the compact and dual local
conditions and Poitou--Tate. These spaces have the same dimension $r$
by conjugation. Indeed conjugation interchanges the two constituents
and their local conditions. Let $n=\operatorname{rank}E(\mathbf Q)$.
The trace-zero isogeny $[\delta]$ exchanges the conjugation eigenspaces
of $E(K)\otimes\mathbf Q_p$ bijectively, so both have dimension $n$.
Conjugation exchanges the CM projections, which therefore both have
dimension $n$. The Kummer maps give $r\ge n$.

Cancel invertible blocks in the free model of the rational augmentation
complex. Since its derived fibre has just these two cohomology groups,
the remaining presentation is $A_L^r\xrightarrow{D}A_L^r$ in degrees
$1,2$, with $D\equiv0\pmod I$ for the augmentation ideal $I$. Its linear part
is the Bockstein given by $A_L/I^2\to A_L/I$ with kernel $I/I^2$.
The main conjecture supplies a nonzero characteristic element, so the
square matrix $D$ is injective and its determinant generates the
characteristic ideal by the height-one length formula. Combining
\eqref{eq:localselect}, the scalar extension, and
Lemma~\ref{lem:common-katz-branch} identifies $F$ with this determinant
up to one augmentation unit in the corresponding group coordinates.
The analytic weight coordinates have an invertible linear change over
$L$. Hence $F$ has order at least $r$. For $r=2$, its degree-two part
is one common nonzero scalar times the determinant of the first-order
Bockstein. For $r>2$, its degree-two part is zero.

\subsection{Restriction of the polarized height}\label{sec:cmheight}

Under the rank-two hypothesis of Theorem~\ref{thm:pencil}, if $r=2$
both rational Selmer spaces are the projected point spaces.
We explain the first-order comparison in that case. Let $a$ and $b$
be cocycles in the two opposite CM lines, with Weil pairing in
$\mathbf Q_p(1)$. At each finite place one of the classes is strict.
Thus $b\cup a$ is locally trivial and has a global degree-one
primitive $r_{\rm glob}$, by reciprocity for $\mathbf Q_p(1)$.
At a dual-strict place take $b_v=dt_v$ and $r_v=t_v\cup a_v$.
At a primal-strict place take $a_v=ds_v$ and $r_v=-b_v\cup s_v$.
These are the local primitives for lifting through the mixed
extension by $\mathbf Q_p(1)$. When both classes are strict,
the two primitives differ by a coboundary.

If $\lambda$ is an additive Galois character of $\Gamma$, infinitesimal
deformation by $1+\epsilon\lambda$ represents the global Bockstein by
$\lambda\cup a$. To compute its pairing with $b$, put
$w(g)=\lambda(g)b(g)$. The cochain identities give
\[
 dw=-(b\cup\lambda+\lambda\cup b),\qquad
 b\cup\lambda\cup a=d(\lambda\cup r_{\rm glob}-w\cup a).
\]
In the compact-support calculation the local primitives of the left
side are $t_v\cup\lambda_v\cup a_v$ at dual-strict places and
$b_v\cup\lambda_v\cup s_v$ at primal-strict places.
At the former, the restriction of $\lambda\cup r_{\rm glob}-w\cup a$
with $r_{\rm glob}$ replaced by $r_v$ is this primitive. At the latter
it differs by $d(w_v\cup s_v)$ up to the cone convention.
Subtracting the global primitive and evaluating the compact-support
class gives the single signed sum
\[
 \sum_v\operatorname{inv}_v\bigl(\lambda_v\cup(r_{\rm glob}|_v-r_v)\bigr).
\]
The sign is fixed by the chosen Weil and cone conventions, independent
of $\lambda$. Local class field theory converts these evaluations to
the id\`ele character in the mixed-extension height.

Apply Besser's comparison to the full polarized representation
$V_p(E)=V\oplus V^*$ \cite[Theorems~1.1 and 3.3]{Besser}.
The Weil adjoint of each CM idempotent is the other, since Rosati
acts by conjugation. Each line is totally isotropic and their restricted
cross pairing is perfect. The elliptic mixed extension for $a,b$ is
obtained from the opposite-line mixed extension by adding the split
complementary middle summand. In fact the lower extension of
$V\oplus V^*$ by $\mathbf Q_p(1)$ pulls back from $V$, since its
restriction to $V^*$ is zero by isotropy. At $\mathfrak p$ the
crystalline eigenvalues of $\mathbf Q_p(1),V,V^*$ are
$p^{-1},\alpha/p,\alpha^{-1}$, respectively. They are distinct by
slopes and $\alpha\ne1$, even at an anomalous prime. The canonical
Frobenius section consequently respects restriction to the opposite
lines, and the unit-root de Rham complement respects it by CM
stability. Moreover the \'etale $V^*$ has zero de Rham filtration
quotient and invertible $1-\varphi$. The finite Bloch--Kato exact
sequence gives $H^1_f(K_{\mathfrak p},V^*)=0$. At $\mathfrak p^*$
the roles interchange and $H^1_f(K_{\mathfrak p^*},V)=0$.
Local $H^0$ also vanishes on the \'etale lines, so the corresponding
Galois sections on the split extensions are unique. Thus the full
mixed-extension height restricts to the cochain comparison above.
Apply the height theorem first to the additive characters whose
unit restrictions at the two split places are
$(\log_p,\log_p)$ and $(\log_p,-\log_p)$. Both are ramified at both
places. Linearity gives all combinations. This supplies a common
pairing convention for the two Bocksteins.

\subsection{The pencil and its scalar}

The opposite CM idempotents are $(1\pm[\delta]/r_0)/2$. The
cyclotomic form is even under conjugation, the anticyclotomic form
odd, and $[\delta]$ is skew-adjoint. Consequently the plus matrix
on the projected rational point bases is $H$, and the minus matrix
is $J/r_0$ with $J_{12}=j_\delta=-J_{21}$ and $J_{ii}=0$.
For example, expanding the two idempotents gives twice
$h_K^+(P_i,P_j)/4$ in the plus direction and twice
$h_K^-([\delta]P_i,P_j)/(4r_0)$ in the minus direction.
The rational all-place normalizations use norm base change for the
plus direction. In the minus direction the logarithm vanishes at
inert and ramified places by conjugation. At split bad places one
can scale into nonsingular reduction and use the principal-id\`ele
relation to incorporate the denominator intersections into the
local sigma terms. These operations are invariant under a common
multiplication of the points after dividing the bilinear heights by
its square.

By Lemma~\ref{lem:local}, replacing classical sigma by reduced theta
changes a local entry by $s_2z(P)z(Q)$ with the sign of its logarithm.
Let $z=(z(P_1),z(P_2))^{\mathsf t}$. The cyclotomic matrix $H$
therefore changes by $s_2zz^{\mathsf t}$. At the two split places the
logs of $[\delta]P$ are $r_0z(P)$ and $-r_0z(P)$. The paired
anticyclotomic correction in $h_K^-([\delta]P,Q)$ is
$2r_0s_2z(P)z(Q)$, symmetric on rational $P,Q$. It disappears upon
taking the alternating part. In particular one quarter of the
alternating difference of the uncorrected entries gives $j_\delta$.

The character $x^{ea}y^{-eb}$ weights the two logarithms by
$e(a-b)/2$ and $e(a+b)/2$. The determinant of a linear combination
of a symmetric $2\times2$ matrix $H$ and the skew matrix $J$ is
$\det(uH+vJ)=u^2\det H+v^2j_\delta^2$. As $r_0^2=D_K$,
the Bockstein determinant gives \eqref{eq:pencil}, with the common
basis and reciprocity scalar absorbed into $C$. The scalar lies in
$W[1/p]$ by coefficient descent. Simultaneous inversion negates
both linear directions and conjugation exchanges them through the
sign on the anticyclotomic coordinate, neither changing the identified
quadratic form. By \eqref{eq:cyc} and the lower-order vanishing,
\[
 4C\det H=F_2(1,-1)
      =e^2\ell^2\iota(f_0\omega_E)\Omega_p[T^2]L_p(E,T).
\]
For nonzero determinant this gives $4C=A\Omega_p q_p$ and completes
the proof of Theorem~\ref{thm:pencil}.

\begin{corollary}\label{cor:fin}
Let $E/\mathbf Q$ have maximal CM as in Section~\ref{sec:setup}, and
let $p\ge5$ be good and split. If $E(\mathbf Q)$ contains two independent
points and $[T^2]L_p(E,T)\ne0$, its rank and the classical primary
Selmer corank over $\mathbf Q$ are both two. Over $K$ the full Selmer
corank is four, with corank two on each CM line. The primary
Tate--Shafarevich groups over $\mathbf Q$ and $K$ are finite.
\end{corollary}
\begin{proof}
The augmentation presentation gives $F\in I^r$ before the height
comparison. On the cyclotomic line the order is at least $r$.
The parameter $T=(1+p)^{et}-1$ has nonzero first derivative and the
factor in \eqref{eq:cyc} has nonzero constant term. Thus
$\operatorname{ord}_T L_p(E,T)\ge r$. The quadratic coefficient gives
$2\le n\le r\le2$. Restriction identifies the primary Selmer group
over $\mathbf Q$ with the conjugation invariants over $K$, since the
extension has degree two and $p$ is odd. Conjugation exchanges the
two CM lines. The Kummer sequences now give primary Sha of corank
zero over both fields. Finite-coefficient cohomology gives cofinite
generation, hence finiteness.
\end{proof}

This is a consequence of known Selmer bounds. For the cyclotomic
Selmer dual $X$ over $\mathbf Q$, Mazur control identifies the ground
corank with $\dim_{\mathbf Q_p}(X_{(T)}/T X_{(T)})$
\cite{MazurControl}\cite[Theorem~1.2]{Greenberg}. This dimension is
at most the length over the DVR $\mathbf Z_p[[T]]_{(T)}$, namely
$\operatorname{ord}_T L_p(E,T)$ by Rubin's ordinary CM main conjecture
\cite[Theorem~12.3]{Rubin}\cite[Theorem~3.8, Steps~2 and~4]{Banwait}.
The normalization comparison is rational at $(T)$. The use of a
computable cyclotomic upper bound is in the tradition of
Stein--Wuthrich's Iwasawa-theoretic algorithms \cite{SW}.

\begin{corollary}\label{cor:residue}
Take $p$ nonanomalous in the nonanomalous local range of
\cite[Corollaries~6.8--6.9]{Banwait}, with $L(E,1)=0$ and sign $+1$.
Write
$(X,M,Y)=\Omega_p^{-(2e+1)}(F(2,0),F(1,1),F(0,2))$
for the three normalized moments, using the all-index moment
formula \cite[Lemma~6.5 and Corollary~6.8]{Banwait}. Set $B=X-2M+Y$,
$D'=\det H/p^2$ and
$j'=j_\delta/p$. If $q_p$ is defined and integral, and
$c=\iota(f_0\omega_E)(a_p-1)^2$, then
\[
 \frac{B}{2p^2}\equiv c q_pD',\qquad
 \frac{M}{p^2}\equiv c q_p(j')^2/D_K,\qquad
 \frac{X}{p^2}\equiv c q_p\bigl(D'+(j')^2/D_K\bigr)\pmod p.
\]
The cross-product identity $(M/p^2)D'\equiv(B/(2p^2))(j')^2/D_K$
holds in this range without defining $q_p$.
\end{corollary}
\begin{proof}
The ordinary height entries are in $p\mathbf Z_p$ after scaling by
prime-to-$p$ local multipliers in the common range. The bounded Katz
series and vanishing below order two allow its leading quadratic
form to be evaluated at the three points modulo $p^3W$.
The common period factor in the interpolation is $\Omega_p^{2p-1}$.
The quadratic evaluations are $4C(D+(j_\delta)^2/D_K)$ at both
endpoints and $4C(j_\delta)^2/D_K$ at the centre, with $D=\det H$.
Using $4C=A\Omega_pq_p$ and
$\Omega_p^{p-1}\equiv a_p^{-1}\pmod p$ gives the displayed congruences.
Cross-multiplication of the rational leading-term formulas before
reduction gives the last conclusion without a division by either
height coefficient.
\end{proof}
\section{Transport to the non-maximal CM orders}\label{sec:transport}

For a rational CM $j$-invariant the order has ring class number one.
If its conductor is $f>1$, the ring class number formula requires the
maximal order to have class number one and gives
\[
 \prod_{l^a\parallel f} l^{a-1}\bigl(l-({D_K}/{l})\bigr)
       =[\mathcal O_K^\times:\mathcal O_f^\times],
 \qquad \mathcal O_f=\mathbf Z+f\mathcal O_K,
\]
where $({D_K}/{l})$ is the Kronecker symbol. The unit index is 3 for
$D_K=-3$, 2 for $D_K=-4$ and 1 otherwise. In the first two fields the
formula gives $f=2,3$ and $f=2$, respectively. In the other fields a
nontrivial conductor must be 2 with 2 split, which occurs only for
$D_K=-7$ in the class-number-one list. Thus the four non-maximal
order discriminants are $-12,-16,-27,-28$ \cite{Cox}.

The following normalized V\'elu quotients exhibit the needed
$\mathbf Q$-isogenies. The kernel is generated by a point of short
$x$-coordinate $r$ on $y^2=x^3+Ax+B$. For degree 2 it is a root of
the cubic. For degree 3 it is a root of the 3-division polynomial,
and the pair of opposite points is Galois stable. Each target has
$j\ne 0,1728$, so every rational curve with its $j$-invariant is a
quadratic twist and the displayed isogeny twists with it.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rrrrrr}
\toprule
Order disc. & $f$ & $(A,B)$ & $r$ & Quotient $(A',B')$ & Target $j$ \\
\midrule
$-12$ & 2 & $(0,1)$ & $-1$ & $(-15,22)$ & $54000$ \\
$-16$ & 2 & $(-1,0)$ & $1$ & $(-11,-14)$ & $287496$ \\
$-27$ & 3 & $(0,-2)$ & $2$ & $(-120,-506)$ & $-12288000$ \\
$-28$ & 2 & $(-35,-98)$ & $7$ & $(-595,-5586)$ & $16581375$ \\
\bottomrule
\end{tabular}
\caption{Rational isogenies from maximal to non-maximal CM.}
\label{tab:base-isogenies}
\end{table}

\begin{theorem}\label{thm:transport}
Let $E/\mathbf Q$ have rank two and CM by one of the four non-maximal
orders above. Let $\phi:E_0\to E$ be the degree-$f$ rational isogeny
from its maximal-order partner and let $p\ge5$ be good and split.
Keep the maximal partner's Katz measure and both reference periods.
For N\'eron differentials write $\phi^*\eta_E=s\eta_0$. Let $U$ be the
matrix on free Mordell--Weil bases, $I_\phi=|\det U|$ and
$\rho=\Omega_E/\Omega_0$ for the full real periods. Define $H_E$ and
$j_{\delta,E}$ as before, using $[\delta]\in\operatorname{End}^0(E_K)$.
Then $F$ has zero constant and linear terms, and
\[
 F_2(a,b)=C_E\left((a-b)^2\det H_E+(a+b)^2\frac{j_{\delta,E}^2}{D_K}\right),
 \qquad C_E=\left(\frac{I_\phi}{f}\right)^2 C_0.
\]
The coefficient $j_{\delta,E}^2/D_K$ can also be written
$j_{f\delta,E}^2/(f^2D_K)$ using the integral order element.
The Selmer dimension and the alternatives for the scalar in
Theorem~\ref{thm:pencil} transport to $E$.
When $\det H_E\ne0$, one has
\[
 q_p(E)=\rho^{-1}\left(\frac{I_\phi}{f}\right)^2 q_p(E_0),\qquad
 4C_E=A_E\Omega_{p,0}q_p(E),\qquad
 A_E=\iota(f_0\Omega_E/\Omega_{\infty,0})e^2(1-\alpha^{-1})^2.
\]
\end{theorem}

\begin{proof}
On the rational Tate modules the isogeny preserves the CM lines,
Hecke character, conductor $\mathfrak f=(f_0)$, ordinary root and Euler
factors. We choose the same $f_0$ and reference periods on both sides,
so the central Katz function is the same. The dual composition is
$[f]$ and $p\nmid f$. The corresponding $p$-primary Selmer and Sha
groups are isomorphic, by functoriality of the local Kummer maps.

The Bockstein complexes respect the isogeny and its dual. Pullback
of the Weil pairing along the isogeny on both entries multiplies
it by $f$, so the same id\`ele logarithms on the two ordinary
constituents give
\[
 U^{\mathsf t}H_EU=fH_0,\qquad
 (\det U)j_{\delta,E}=f j_{\delta,0}.
\]
The second identity uses the alternating form and the commutation
with $[\delta]$. Thus the signed $j_\delta$ scales linearly, and each
of $\det H_E$ and $j_{\delta,E}^2/D_K$ scales by $(f/I_\phi)^2$.
Substituting in Theorem~\ref{thm:pencil} proves the pencil formula.
When both coefficients vanish it gives the transported choice of
scalar.

The complex lattice inclusion $s\Lambda_0\subset\Lambda_E$ has
index $f$, so the areas scale by $|s|^2/f$. On real points the full
periods are the Haar masses for the absolute N\'eron differentials.
Changing variables on the image gives
\[
 \rho=|s|\,\frac{[E(\mathbf R):\phi E_0(\mathbf R)]}
                   {|\ker(\phi:E_0(\mathbf R)\to E(\mathbf R))|}.
\]
The real kernel and cokernel are killed by $f$, and the integral
N\'eron factors of the two dual maps have product $f$. Hence $s$
and $\rho$ are $p$-adic units. Ordinary interpolation with the same
twisted complex $L$-values, Euler factors and Gauss sums gives
$L_p(E,T)=\rho^{-1}L_p(E_0,T)$, by uniqueness of the bounded measure.
The quotient identities now follow from the determinant and
period factors.
\end{proof}

\paragraph{Period and theta normalizations.}
Transport of the formal logarithm through $\phi$ gives formal period
$s\Omega_{p,0}$ relative to $\eta_E$. For the literal order-lattice
scale, $f\Lambda_E/(s\Omega_{\infty,0})$ is an index-$f$ sublattice of
$\mathcal O_K$ containing $f\mathcal O_K$. Its residue line is not
$\mathcal O_K$-stable, since its endomorphism order is non-maximal.
In the four cases the quotient rings are respectively $\mathbf F_4$,
$\mathbf F_2[\varepsilon]/(\varepsilon^2)$,
$\mathbf F_3[\varepsilon]/(\varepsilon^2)$ and
$\mathbf F_2\times\mathbf F_2$. Their nonstable lines are generated
by units and are permuted transitively by the global units. Thus
$\Lambda_E=(s\epsilon/f)\Omega_{\infty,0}\mathcal O_f$ for a unit
$\epsilon$ of $\mathcal O_K$. The matched formal period is
$(s\iota(\epsilon)/f)\Omega_{p,0}$. These matched factors cancel in
the product of the formal period and the real-to-complex period
ratio up to the factor $\rho$. The interpolation used in the theorem
is the one for the maximal partner.

The target weight-two constant satisfies
\[
 s^2s_2(E)=f s_2(E_0)+\sum_{Q\ne O\in\ker\phi}X_0(Q).
\]
Indeed $s\zeta_E(sz)-\sum_Q\zeta_0(z+u_Q)$ has no poles and its
derivative is periodic, where $u_Q$ lifts the kernel point $Q$.
It is affine with linear coefficient $\sum_{Q\ne O}X_0(Q)$ by
$\zeta_0'=-\wp_0$. The conjugate-linear quasi-periods cancel by the
area relation. Comparison of the remaining quasi-periods gives
the identity. Differentiating gives the trace relation for the
ordinary unit-root complement. On a long model the slope is
$s_2+b_2/12$.

\paragraph{Local factors and the quotients.}
The finite Tamagawa ratio at each prime is the ratio of cokernel size
to kernel size on rational points of the N\'eron component groups.
The rational torsion ratio is the corresponding ratio on torsion.
Both are supported at primes dividing $f$ by the dual composition;
these factors are $p$-adic units. The same projection and real
period formulas give the relative change of the analytic real BSD
quotient. Write $B(E)=\prod_{l<\infty}c_l(E)/\#E(\mathbf Q)_{\rm tors}^2$.
Classical isogeny invariance, when Sha is finite, gives this same
relative factor for $B(E)\#\Sha(E/\mathbf Q)$ \cite{CasselsBSD}.
The ordinary $p$-adic BSD conjecture is likewise invariant under
isogeny \cite[Proposition~3.1.3(1)]{Disegni}. The identities here
specify the exact change in the normalized quotients.
Corollary~\ref{cor:fin} also transfers to $E$, since independence,
nonvanishing of the coefficient and primary Sha are preserved by
this isogeny.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rrrrrrr}
\toprule
Order disc. & $t$ & $I_\phi$ & $\rho$ & $s_2(E)$ &
 $\rho^{-1}(I_\phi/f)^2$ & $B(E)/B(E_0)$ \\
\midrule
$-12$ & $37$ & 2 & $1$ & $-37$ & $1$ & $1$ \\
$-16$ & $34$ & 2 & $1/2$ & $34$ & $2$ & $2$ \\
$-27$ & $-31$ & 3 & $1$ & $-186$ & $1$ & $1$ \\
$-28$ & $11$ & 1 & $1$ & $99$ & $1/4$ & $1/4$ \\
\bottomrule
\end{tabular}
\caption{Exact factors on the four non-maximal models used below.}
\label{tab:transport}
\end{table}

\section{Recovery from critical Hecke values}\label{sec:recovery}

Return to the maximal-order setting of Theorem~\ref{thm:pencil}. Write $e=p-1$, $\ell=\log_p(1+p)$, and $V(t)=(1+p)^t-1$. Use the same differential and periods as in the pencil. For the moment normalization, let $\varpi=\psi(\mathfrak p)$ and take the embedding $\iota$ at which $v_p(\varpi)=1$. The ordinary root is $\alpha=\iota(\overline\varpi)$. For integers $k\ge l\ge0$ divisible by $e$, put $w=k+l+1$ and
\begin{equation}\label{eq:rec-moments}
\begin{aligned}
N(k,l)={}&\left(\frac{f_0}{\Omega_\infty}\right)^w
    k!\left(\frac{2\pi}{\sqrt{|D_K|}}\right)^l
    \left(1-\frac{\varpi^w}{p^{l+1}}\right)
    \left(1-\frac{\varpi^w}{p^{k+1}}\right)
    L_{\mathfrak f}(\overline\psi^{\,w},k+1),\\
F(k/e,l/e)={}&\Omega_p^w\,\iota N(k,l).
\end{aligned}
\end{equation}
Here $\iota$ is extended to the algebraic normalized values as needed. The archimedean factor follows from the area of the lattice and the cancellation of $(N\mathfrak f)^l$ between the class sum and the moment. The unit character at the conductor is unchanged since $w\equiv1$ modulo the number of roots of unity in $K$. The factorial, periods and Euler factors in \eqref{eq:rec-moments} are those of the Katz interpolation formula in the cone $k\ge l\ge0$ \cite[Theorem~3.11 and Corollary~3.12]{BK}\cite[Proposition~5.2 and Lemma~6.5]{Banwait}.

\subsection{Integral interpolation and the formal period}

Let $W$ be the ring of integers of the completed maximal unramified extension of $\mathbb Q_p$, and let $\varphi$ be arithmetic Frobenius on $W$. The $W$-valued bounded measure gives $F(a,b)=\mathcal F(V(a),V(b))$ with $\mathcal F\in W[[V_1,V_2]]$. In fact $e\log_p\langle x\rangle/\ell$ and $-e\log_p\langle y\rangle/\ell$ are in $\mathbb Z_p$. The corresponding binomial expansions have integral coefficients before integration. The period satisfies $\Omega_p^\varphi=\alpha^{-1}\Omega_p$ \cite[proof of Corollary~6.9]{Banwait}\cite[Lemma~2.2]{Calonge}. A substitute period $\Omega_\circ\in W^\times$ satisfying that same equation can be computed from $\alpha$. Choose a nonzero solution of $X^{p-1}=\overline\alpha^{-1}$ in the residue field, then lift one digit at a time using surjectivity of $X^p-\overline\alpha^{-1}X$ over $\overline{\mathbb F}_p$.

The ratio $\Omega_\circ/\Omega_p$ lies in $\mathbb Z_p^\times$. Consequently
\[
 \widetilde F(a,b)=\Omega_p^{-1}
       (\Omega_\circ/\Omega_p)^{e(a+b)}F(a,b)
\]
is still integral in the variables $V_1,V_2$. The unit multiplier after $\Omega_p^{-1}$ has constant term $1$. At the interpolation nodes its values are $\Omega_\circ^{k+l}\iota N(k,l)$ for $a=k/e$ and $b=l/e$. If $F$ has zero constant and linear terms, the same holds for $\widetilde F$, with homogeneous quadratic term $F_2/\Omega_p$ in the weight variables. In particular the quadratic term is independent of $\Omega_\circ$.

\begin{lemma}[Precision of interpolation]\label{lem:rec-precision}
Let $G\in V^2W[[V]]$, let $m\ge1$, and put $V_n=(1+p)^n-1$ for $1\le n\le m$. Define
\[
 S=m+v_p(m!),\qquad
 L_n=\prod_{\substack{1\le i\le m\\i\ne n}}\frac{-V_i}{V_n-V_i}.
\]
Then the coefficient of $t^2$ in $G(V(t))$ is congruent to
\[
 \ell^2\sum_{n=1}^m L_n\frac{G(V_n)}{V_n^2}\pmod{p^{2+S}W}.
\]
It suffices to know each undivided value to absolute precision $S+2+2v_p(n)-v_p\binom mn$.
\end{lemma}

\begin{proof}
Divide $G/V^2$ by the distinguished polynomial $P_m(V)=\prod_{n=1}^m(V-V_n)$ in $W[[V]]$. The remainder is the interpolation polynomial of degree less than $m$. At zero it differs from $(G/V^2)(0)$ by a multiple of $P_m(0)$, of valuation $S$. Here $v_p(V_n)=1+v_p(n)$ and $v_p(V_n-V_i)=1+v_p(n-i)$, so $v_p(L_n)=v_p\binom mn$. Dividing the samples by $V_n^2$ incurs the claimed precision loss. Finally $V(t)^2=\ell^2 t^2+O(t^3)$, and $v_p(\ell)=1$.
\end{proof}

\subsection{Three equal-weight rays}

Set $D=\det H$ and $A=\iota(f_0\omega_E)e^2(1-\alpha^{-1})^2$, using the real period ratio $\omega_E=\Omega_E/\Omega_\infty$. The factor $A$ is nonzero since $\alpha$ is a Frobenius root of complex absolute value $\sqrt p$. Recall the exact cyclotomic comparison
\begin{equation}\label{eq:rec-cyc}
 F(t,-t)=L_p^{\rm Katz}((1+p)^{et}-1),\qquad
 L_p(E,T)=(\iota(f_0\omega_E)\Omega_p)^{-1}U(T)L_p^{\rm Katz}(T),\quad U(0)=1.
\end{equation}
This uses the full real N\'eron period in $L_p(E,T)$ \cite[Lemma~3.5]{Banwait}.

\begin{theorem}[Three-ray recovery]\label{thm:rec-three}
Suppose $D\ne0$ and $L_p(E,T)$ vanishes to order at least two at $T=0$. For example, the latter holds when $L(E,1)=0$ and the root number is $+1$ \cite[Proposition~6.1]{Banwait}. For $1\le n\le m$, use the three critical values indexed by
\[
 (k,l)=(4en,0),\quad(3en,en),\quad(2en,2en).
\]
At the input precisions of Lemma~\ref{lem:rec-precision}, these values determine
\[
 q_p=\frac{\ell^2[T^2]L_p(E,T)}{(1-\alpha^{-1})^2D}
 \qquad\text{to absolute precision}\qquad
 2+S-v_p(A)-v_p(D),
\]
provided the normalization and height denominator are supplied to the required precision. The interpolation uses only the cyclotomic specialization and the bounded two-variable measure.
\end{theorem}

\begin{proof}
Consider the integral series in $V=V(t)$ obtained from
\begin{equation}\label{eq:rec-three-diff}
 G(V(t))=\frac{\widetilde F(4t,0)-2\widetilde F(3t,t)+\widetilde F(2t,2t)}2.
\end{equation}
Its constant and linear terms cancel. For any quadratic form in $(a,b)$, use the coordinates $u=a+b$, $v=a-b$. On the three rays $u=4t$ is fixed and $v$ takes the values $4t,2t,0$. The divided second difference cancels the $u^2$ and $uv$ terms and gives four times the coefficient of $v^2$. Thus the coefficient of $t^2$ in \eqref{eq:rec-three-diff} is $F_2(1,-1)/\Omega_p$. This conclusion also holds if $F$ has lower-order terms away from the cyclotomic line. The common multiplier $(\Omega_\circ/\Omega_p)^{4et}$ factors out of the difference, which already has order at least two. All three inputs at a given $n$ have weight $4en+1$ and share their period multiplier. By \eqref{eq:rec-cyc}, the coefficient in question is $A D q_p$. Apply Lemma~\ref{lem:rec-precision} to \eqref{eq:rec-three-diff} and divide by $AD$. The output is a congruence over $\mathbb Q_p$ since $q_p\in\mathbb Q_p$.
\end{proof}

The numerator bound $2+S$ is optimal for these samples in the integral-germ model. In the period-normalized series, set $u=(1+V_1)(1+V_2)-1$. A perturbation by
\[
 V_1^2\prod_{n=1}^m\bigl(u-((1+p)^{4n}-1)\bigr)
\]
vanishes on each of the three rays at all sampled integers. On the cyclotomic line $u=0$, its quadratic coefficient in $t$ has valuation $2+S$. This optimality concerns the information in the finite samples for an integral power series. The perturbation need not be a Katz measure of an elliptic curve or have a prescribed full height pencil.

\subsection{Single rays and degenerate heights}

Assume the two-variable pencil and set $J=j_\delta^2/D_K$. When $(D,J)\ne(0,0)$, let $Q=4C/(A\Omega_p)$ be the unique normalized scalar of the pencil. It agrees with $q_p$ for $D\ne0$. The normalized quadratic coefficients on the central and edge rays are
\[
  \Omega_p^{-1}F_2(1,1)=A Q J,
  \qquad
  \Omega_p^{-1}F_2(1,0)=\tfrac14 A Q(D+J).
\]

\begin{theorem}[Central and edge recovery]\label{thm:rec-degen}
For $J\ne0$, the $m$ diagonal values $N(en,en)$ determine $Q$ to absolute precision $2+S-v_p(A)-v_p(J)$. For $D+J\ne0$, the $m$ edge values $N(en,0)$ determine it to absolute precision $2+S-v_p(A)-v_p(D+J)$. These conclusions have the input and denominator precision requirements of Lemma~\ref{lem:rec-precision} and Theorem~\ref{thm:rec-three}.
\end{theorem}

\begin{proof}
Restrict $\widetilde F$ to $(t,t)$ or $(t,0)$, respectively. The resulting series belongs to $V^2W[[V]]$ because the pencil has zero constant and linear terms. Its coefficient of $t^2$ is the stated multiple of $Q$. Interpolate and divide.
\end{proof}

At $D=0$, $J\ne0$, this recovers the normalized pencil scalar, while the cyclotomic height quotient is undefined. If $J=0$ and $D\ne0$, the edge or the three-ray formula is available. If $D+J=0$ and $J\ne0$, the central ray is available. If both $D$ and $J$ vanish, the quadratic identity determines no scalar. Over the split field $D_K$ is a $p$-adic unit, so $v_p(J)=2v_p(j_\delta)$. The formula records this entire valuation loss. Taking the better of the two single rays gives the height loss
\[
 \min\{v_p(J),v_p(D+J)\}=\min\{v_p(D),v_p(J)\},
\]
where $v_p(0)=+\infty$. Thus even when the central mixed-height valuation is large, the edge may retain more digits. None of these alternatives substitutes a computed zero residue for exact vanishing of a height.

For clarity, the exact bound in the formal model with a prescribed pencil and only the central samples can also be stated. Write $c=v_p(A)$ and $h=\min(v_p(D),v_p(J))$, and suppose $J\ne0$. Integrality of the two-variable quadratic coefficient imposes $Q\in p^{2-c-h}W$. Indeed the two coefficients $D+J$ and $2(J-D)$ of the pencil have minimum valuation $h$. The optimal absolute precision in this model is
\[
 b=\max\{2-c-h,\,2+S-c-v_p(J)\}.
\]
To see sharpness, for a change $\Delta Q\in p^b W$ write $B_2$ for the induced integral change of the quadratic form in $(V_1,V_2)$. Write $B_2(V,V)=b_0V^2$, with $v_p(b_0)\ge S$. The change
\[
 B_2(V_1,V_2)+b_0 V_1^2P_m(V_1)/P_m(0)-B_2(V_1,V_1)
\]
is integral. Its quadratic part is $B_2$ and it vanishes at every sampled diagonal node. Conversely both stated restrictions on $\Delta Q$ follow from integrality and Lemma~\ref{lem:rec-precision}. The model concerns exact moments at the prescribed nodes after a fixed period normalization.

If the normalized values $\iota N(k,l)$ in the interpolation cone are known to lie in $\mathbb Q_p$, the interpolation can be made over $\mathbb Z_p$. In that case set $c_0=-e\log_p(\alpha)/\ell$. Comparing Frobenius on the interpolated values gives
\[
 \widetilde{\mathcal F}^{\varphi}=(1+V_1)^{c_0}(1+V_2)^{c_0}\widetilde{\mathcal F},
 \qquad \widetilde{\mathcal F}(V(a),V(b))=\widetilde F(a,b).
\]
The identity theorem applies first with fixed integral $b$ and $a=b+p^r$, then with $b=p^r$. Solve $U_0^\varphi=(1+V)^{c_0}U_0$ for $U_0\in1+VW[[V]]$ coefficient by coefficient using surjectivity of $\varphi-1$. The quotient $\widetilde{\mathcal F}/(U_0(V_1)U_0(V_2))$ is Frobenius-fixed and has the same quadratic term. Thus $Q\in\mathbb Q_p$ under this condition, including when $D=0$ and $J\ne0$.

\subsection{Finite differences and independence of the lift}

Let $F_{\rm line}(t)$ denote the restriction to a line with integral weight directions and total weight $d t$, lying in the interpolation cone at all nonnegative integers. One may also take the divided second difference with common total weight as in \eqref{eq:rec-three-diff}, before applying its period correction. Suppose the resulting function belongs to $t^2 W[[t]]$ and is formed from the bounded measure as above. Write $\beta=\Omega_p^{ed}$ and $M_n=F_{\rm line}(n)/(\Omega_p\beta^n)$. Since $\Omega_p^{e}\equiv\alpha^{-1}\pmod{pW}$, choose any lift $\beta_0\in\mathbb Z_p^\times$ of the residue of $\beta$. Put
\[
 S_m(\beta_0)=\sum_{n=1}^{m}(-1)^{n+1}\binom mn\frac{\beta_0^n M_n}{n^2},\qquad
 B_p(m)=v_p(m!)+\min_{r\ge m+2}\bigl(r-v_p(r!)\bigr).
\]
Then
\begin{equation}\label{eq:rec-lift}
 S_m(\beta_0)\equiv \Omega_p^{-1}[t^2]F_{\rm line}(t)
       \pmod{p^{B_p(m)}W}.
\end{equation}
In particular the stated accuracy is uniform in the lift. More precisely, if $v_p(\beta'_0-\beta_0)=q\ge1$, the two sums agree modulo $p^{B_p(m)+q-1}W$. To obtain the first precision by termwise reductions, $M_n$ must be known to absolute precision $B_p(m)+2v_p(n)-v_p\binom mn$.

Here the analytic function supplying the samples is
\[
 g_{\beta_0}(t)=\exp\bigl(t\log_p(\beta_0/\beta)\bigr)
       \frac{F_{\rm line}(t)}{\Omega_p t^2}.
\]
Its constant term is independent of the lift. The coefficient of degree $r$ has valuation at least $r+2-v_p((r+2)!)$. To see this, each measure exponential contributing to $F_{\rm line}$ has its argument in $pW$ before multiplication by $t$. Multiplication by the period exponential preserves the bound, using the integrality of the binomial coefficients for the convolution. The alternating binomial sum kills degrees $1,\ldots,m-1$, and in each degree $r\ge m$ its value is a multiple of $m!$ by the Stirling number identity. This proves \eqref{eq:rec-lift}. For two lifts, their analytic functions differ by multiplication by $\exp(t\log_p(\beta'_0/\beta_0))-1$. Every coefficient in that factor has positive degree and gains at least $q-1$ in the same convolution, proving the stronger congruence. On the central Gaussian ray this recovers the lift-independence precision of \cite[Theorem~3.7]{Calonge}. Division by the applicable height and Euler factor reduces the absolute precision by its valuation.

A residue lift also suffices in the integral interpolation of Lemma~\ref{lem:rec-precision} for $m\le p-1$. Replacing the exact period by $\beta_0$ multiplies the $V^2$-divided series by $(1+V)^c$, where $c=\log_p(\beta_0/\beta)/\ell\in W$. Its coefficients of degrees less than $m$ are integral and its constant is $1$. At $V=V_n$, each term of degree $r\ge m$ has valuation at least $r-v_p(r!)\ge m$. The product may therefore be replaced at those nodes modulo $p^m$ by its integral truncation factor. The Lagrange weights are integral, $S=m$, and the quadratic coefficient retains precision $m+2$. This variant needs only the period residue at the sample counts used below.

\section{Certified twists and quotient survey}\label{sec:survey}

Here $d$ is the squarefree positive integer with $K=\mathbf Q(\sqrt{-d})$,
and $D$ is the CM order discriminant. For a maximal order, $t$ is the
quadratic twist of the base in Cremona notation. For a non-maximal
order, the base and $t$ describe the maximal partner and the displayed
model is its non-maximal quotient. The ordinary and real heights use
the points in Table~\ref{tab:points} on the models of Table~\ref{tab:models}.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rrlrl}
\toprule
$D$ & $t$ & Base & $N$ & $[a_1,a_2,a_3,a_4,a_6]$ \\
\midrule
$-16$ & $34$ & \texttt{32a1} & 18496 & $[0,0,0,-12716,-550256]$ \\
$-8$ & $-21$ & \texttt{256a1} & 112896 & $[0,0,0,-1470,-19208]$ \\
$-8$ & $-17$ & \texttt{256a1} & 73984 & $[0,1,0,-963,-10511]$ \\
$-3$ & $-31$ & \texttt{27a1} & 25947 & $[0,0,1,0,201089]$ \\
$-27$ & $-31$ & \texttt{27a1} & 25947 & $[0,0,1,-259470,50875580]$ \\
$-12$ & $37$ & \texttt{36a1} & 49284 & $[0,0,0,-20535,1114366]$ \\
$-7$ & $11$ & \texttt{49a1} & 94864 & $[0,0,0,-4235,-130438]$ \\
$-7$ & $53$ & \texttt{49a1} & 137641 & $[1,-1,1,-6145,-226432]$ \\
$-28$ & $11$ & \texttt{49a1} & 94864 & $[0,0,0,-71995,-7434966]$ \\
$-11$ & $-39$ & \texttt{121b1} & 184041 & $[0,0,1,-11154,-465215]$ \\
$-11$ & $-19$ & \texttt{121b1} & 43681 & $[0,1,1,-2647,-54675]$ \\
$-19$ & $-79$ & \texttt{361a1} & 2253001 & $[0,0,1,-237158,-44496770]$ \\
$-19$ & $-67$ & \texttt{361a1} & 1620529 & $[0,0,1,-170582,-27143861]$ \\
$-43$ & $-13$ & \texttt{1849a1} & 4999696 & $[0,0,0,-2325440,-1364917008]$ \\
$-43$ & $-11$ & \texttt{1849a1} & 223729 & $[0,0,1,-104060,-12920350]$ \\
$-67$ & $-263$ & \texttt{4489a1} & 310499641 & $[0,0,1,-509775530,-4430131252878]$ \\
$-163$ & $-55$ & \texttt{26569a1} & 80371225 & $[0,0,1,-6577620500,-205329492173094]$ \\
\bottomrule
\end{tabular}
\caption{Minimal models of the seventeen rank-two curves in the survey.}
\label{tab:models}
\end{table}

\begin{table}[htbp]
\centering\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{rrll}
\toprule
$D$ & $t$ & $P_1$ & $P_2$ \\
\midrule
$-16$ & $34$ & $\bigl(\frac{-1071}{16},\frac{2023}{64}\bigr)$ & $\bigl(\frac{-596}{9},\frac{-1016}{27}\bigr)$ \\
$-8$ & $-21$ & $\bigl(-21,49\bigr)$ & $\bigl(44,36\bigr)$ \\
$-8$ & $-17$ & $\bigl(-15,28\bigr)$ & $\bigl(113,1156\bigr)$ \\
$-3$ & $-31$ & $\bigl(31,-481\bigr)$ & $\bigl(\frac{217}{4},\frac{4801}{8}\bigr)$ \\
$-27$ & $-31$ & $\bigl(310,-481\bigr)$ & $\bigl(\frac{426529}{1444},\frac{3869419}{54872}\bigr)$ \\
$-12$ & $37$ & $\bigl(\frac{185}{4},\frac{-4107}{8}\bigr)$ & $\bigl(\frac{1665}{4},\frac{64343}{8}\bigr)$ \\
$-7$ & $11$ & $\bigl(133,1288\bigr)$ & $\bigl(154,1694\bigr)$ \\
$-7$ & $53$ & $\bigl(146,1331\bigr)$ & $\bigl(\frac{19545341}{69169},\frac{79866943067}{18191447}\bigr)$ \\
$-28$ & $11$ & $\bigl(375,-4278\bigr)$ & $\bigl(330,-2178\bigr)$ \\
$-11$ & $-39$ & $\bigl(143,929\bigr)$ & $\bigl(\frac{5993}{49},\frac{3800}{343}\bigr)$ \\
$-11$ & $-19$ & $\bigl(63,180\bigr)$ & $\bigl(2229,105231\bigr)$ \\
$-19$ & $-79$ & $\bigl(15010,1837974\bigr)$ & $\bigl(\frac{66281}{4},\frac{17056649}{8}\bigr)$ \\
$-19$ & $-67$ & $\bigl(1273,42645\bigr)$ & $\bigl(\frac{11423773561}{338724},\frac{1220904296877977}{197137368}\bigr)$ \\
$-43$ & $-13$ & $\bigl(1889,31351\bigr)$ & $\bigl(\frac{150855159833}{49716601},\frac{48971676677944853}{350551753651}\bigr)$ \\
$-43$ & $-11$ & $\bigl(\frac{1505}{4},\frac{8725}{8}\bigr)$ & $\bigl(698,15953\bigr)$ \\
$-67$ & $-263$ & $\bigl(\frac{667494}{25},\frac{124538722}{125}\bigr)$ & $\bigl(\frac{21663354139290}{35628961},\frac{100759181582837808669}{212669268209}\bigr)$ \\
$-163$ & $-55$ & $\bigl(\frac{4939933641}{2116},\frac{346989184941393}{97336}\bigr)$ & $\bigl(\frac{113243245105}{820836},\frac{28927551283733467}{743677416}\bigr)$ \\
\bottomrule
\end{tabular}
\caption{Point coordinates on the models in Table~\ref{tab:models}.}
\label{tab:points}
\end{table}
\FloatBarrier

The 58 rows of Table~\ref{tab:quotients} are the certified quotient
comparisons. Algebraic rank is established by two descents on the
model, by the cyclotomic bound of Corollary~\ref{cor:fin}, or by
isogeny from a maximal partner of rank certified by two descents.

The first sample covered five non-Gaussian fields at twelve fixed
primes. Of 120 slots, 75 were excluded by the good split,
nonanomalous and local unit gates, and all 45 eligible rows passed
the third-digit comparison. The additional tests used the same
local gates. The final column marks separate independent
reproductions of the quotient at the displayed precision.

\par\medskip
\begingroup\small\centering
\refstepcounter{table}\label{tab:quotients}
\tablename~\thetable: Cyclotomic quotient survey. Each row has modulus $p^3$.\par
\smallskip
\begin{tabular}{rrrrll}
\toprule
$D$ & $t$ & $p$ & $q_p\bmod p^3$ & Algebraic rank certificate & Independently reproduced \\
\midrule
$-16$ & $34$ & 5 & 2 & Isogeny & \textemdash \\
$-16$ & $34$ & 13 & 2 & Isogeny & \textemdash \\
$-8$ & $-21$ & 11 & 4 & 2-descent & Yes \\
$-8$ & $-21$ & 17 & 4 & 2-descent & Yes \\
$-8$ & $-21$ & 19 & 4 & 2-descent & \textemdash \\
$-8$ & $-21$ & 41 & 4 & 2-descent & \textemdash \\
$-8$ & $-21$ & 43 & 4 & 2-descent & \textemdash \\
$-8$ & $-17$ & 11 & 2 & 2-descent & Yes \\
$-8$ & $-17$ & 19 & 2 & 2-descent & Yes \\
$-8$ & $-17$ & 41 & 2 & 2-descent & \textemdash \\
$-8$ & $-17$ & 43 & 2 & 2-descent & \textemdash \\
$-3$ & $-31$ & 7 & 4 & 2-descent & Yes \\
$-3$ & $-31$ & 13 & 4 & 2-descent & \textemdash \\
$-27$ & $-31$ & 7 & 4 & Isogeny & Yes \\
$-27$ & $-31$ & 13 & 4 & Isogeny & Yes \\
$-12$ & $37$ & 7 & 2 & Isogeny & \textemdash \\
$-12$ & $37$ & 13 & 2 & Isogeny & \textemdash \\
$-7$ & $11$ & 23 & 8 & 2-descent & Yes \\
$-7$ & $11$ & 29 & 8 & 2-descent & \textemdash \\
$-7$ & $11$ & 37 & 8 & 2-descent & \textemdash \\
$-7$ & $11$ & 43 & 8 & 2-descent & \textemdash \\
$-7$ & $53$ & 11 & 2 & 2-descent & Yes \\
$-7$ & $53$ & 23 & 2 & 2-descent & Yes \\
$-7$ & $53$ & 29 & 2 & 2-descent & \textemdash \\
$-7$ & $53$ & 37 & 2 & 2-descent & \textemdash \\
$-7$ & $53$ & 43 & 2 & 2-descent & \textemdash \\
$-28$ & $11$ & 23 & 2 & Isogeny & \textemdash \\
$-28$ & $11$ & 29 & 2 & Isogeny & \textemdash \\
$-11$ & $-39$ & 5 & 4 & 2-descent & Yes \\
$-11$ & $-39$ & 23 & 4 & 2-descent & \textemdash \\
$-11$ & $-39$ & 31 & 4 & 2-descent & \textemdash \\
$-11$ & $-39$ & 37 & 4 & 2-descent & \textemdash \\
$-11$ & $-19$ & 5 & 4 & 2-descent & Yes \\
$-11$ & $-19$ & 23 & 4 & 2-descent & Yes \\
$-11$ & $-19$ & 31 & 4 & 2-descent & \textemdash \\
$-11$ & $-19$ & 37 & 4 & 2-descent & \textemdash \\
$-19$ & $-79$ & 5 & 4 & 2-descent & Yes \\
$-19$ & $-79$ & 7 & 4 & 2-descent & Yes \\
$-19$ & $-79$ & 11 & 4 & 2-descent & \textemdash \\
$-19$ & $-79$ & 17 & 4 & 2-descent & \textemdash \\
$-19$ & $-79$ & 23 & 4 & 2-descent & \textemdash \\
\bottomrule
\end{tabular}\par
\endgroup

\newpage
\begingroup\small\centering
\begin{tabular}{rrrrll}
\multicolumn{6}{l}{\tablename~\ref{tab:quotients} (continued)}\\
\toprule
$D$ & $t$ & $p$ & $q_p\bmod p^3$ & Algebraic rank certificate & Independently reproduced \\
\midrule
$-19$ & $-67$ & 7 & 4 & 2-descent & Yes \\
$-19$ & $-67$ & 11 & 4 & 2-descent & \textemdash \\
$-19$ & $-67$ & 17 & 4 & 2-descent & \textemdash \\
$-19$ & $-67$ & 23 & 4 & 2-descent & \textemdash \\
$-43$ & $-13$ & 11 & 2 & 2-descent & \textemdash \\
$-43$ & $-13$ & 17 & 2 & 2-descent & \textemdash \\
$-43$ & $-13$ & 23 & 2 & 2-descent & \textemdash \\
$-43$ & $-13$ & 31 & 2 & 2-descent & \textemdash \\
$-43$ & $-13$ & 41 & 2 & 2-descent & \textemdash \\
$-43$ & $-11$ & 13 & 2 & 2-descent & \textemdash \\
$-43$ & $-11$ & 17 & 2 & 2-descent & \textemdash \\
$-43$ & $-11$ & 23 & 2 & 2-descent & \textemdash \\
$-43$ & $-11$ & 31 & 2 & 2-descent & \textemdash \\
$-43$ & $-11$ & 41 & 2 & 2-descent & \textemdash \\
$-67$ & $-263$ & 17 & 8 & Cyclotomic bound & Yes \\
$-67$ & $-263$ & 19 & 8 & Cyclotomic bound & Yes \\
$-163$ & $-55$ & 43 & 8 & Cyclotomic bound & Yes \\
\bottomrule
\end{tabular}\par
\endgroup
\medskip

The two large-conductor twists use the cyclotomic bound. Their
nonzero $[T^2]L_p$ residues are $1405$ and $5450$ at $p=17,19$ for
$d=67$, and $52053$ at $p=43$ for $d=163$, each modulo $p^3$.
Exact finite reductions witness two independent point directions.
Exact twisted central symbols and two Mellin enclosures show
analytic rank two. The enclosures place $L''(E,1)/2$ in
$(23.2175,23.2176)$ and $(29.3105,29.3107)$, respectively.

\subsection{Critical-value recovery tests}

The in-cone three-ray method was applied to the eight pairs in
Table~\ref{tab:rays}. The two $d=11,p=5$ pairs have direct conductor
\mbox{torsion-trace} evaluations checked against rigorous Mellin values.
One uses the reduced Kronecker theta expansion at the primitive
division points, fixes the phase through a Weil-pairing Gauss sum and a
low-order coordinate trace on the untwisted curve, and sums over
Frobenius orbits. All eighteen comparisons agree modulo $5^5$ before
and after applying both Euler factors. For the other six pairs we use
two Mellin implementations with independent coefficient streams,
period computations and integral splits. These sixty-six comparisons
across both groups give the same quotients as the cyclotomic table.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rrrrrl}
\toprule
$d$ & $t$ & $p$ & Nodes per ray & $q_p$ and modulus & Input comparison \\
\midrule
2 & -17 & 11 & 2 & $2\bmod 121$ & Two Mellin evaluations \\
7 & 53 & 11 & 2 & $2\bmod 121$ & Two Mellin evaluations \\
11 & -39 & 5 & 3 & $4\bmod 125$ & Torsion trace and Mellin \\
11 & -19 & 5 & 3 & $4\bmod 125$ & Torsion trace and Mellin \\
19 & -79 & 5 & 4 & $4\bmod 125$ & Two Mellin evaluations \\
19 & -79 & 7 & 3 & $4\bmod 343$ & Two Mellin evaluations \\
19 & -67 & 7 & 3 & $4\bmod 343$ & Two Mellin evaluations \\
43 & -11 & 13 & 2 & $2\bmod 169$ & Two Mellin evaluations \\
\bottomrule
\end{tabular}
\caption{Three-ray recovery on the tested pairs.}
\label{tab:rays}
\end{table}

In the Mellin methods the algebraic denominator must be bounded
before recognition. For the fields in the eight critical-value tests the unit group is
$\{\pm1\}$. With $F_0=f_0\omega_E$ and weights $w=k+l+1\equiv1\pmod4$,
CM reciprocity places the class sum in $K$ and the Hecke value is real.
The undepleted normalized value divided by $F_0$ is rational, since
$F_0^{w-1}=\operatorname{N}(F_0)^{(w-1)/2}$. If $n$ is the positive
integer generating $\mathfrak f\cap\mathbf Z$, each conductor point has
integral $n^2 x_E$ and $n^3 y_E$. The formal equation $[n](t)=nt+O(t^2)$
gives this at a nonintegral point. For
$Z(P)=\zeta(z_P)-s_2z_P-\overline{z_P}/A_\omega$, zeta addition along
the nonzero multiples of a primitive point shows that $12n^2Z(P)$
is integral. Indeed $nZ(P)$ is minus the sum of the chord slopes,
and their squares are sums of three short $X$-coordinates.

Write $B_0'=12n^2\operatorname{den}(b_2/12+s_2)$ and let $\beta_r$ be
the $r$th coefficient of $v/\vartheta(v)$. In the translated theta
expansion the exponent is the integral of $Z$ along the second
coordinate. Each higher derivative is an invariant derivative of
$-x_E-b_2/12-s_2$. The invariant derivation increases weighted degree
by at most one on $x_E,y_E$ of weights two and three. Thus replacing
both variables by $B_0'$ times the variables makes the exponent integral
in the divided-power basis, as is its exponential by the derivative
recursion. Multiplication by $v/\vartheta(v)$ bounds the denominator
of the normalized class sum divided by $F_0$ by
\[
 \operatorname{N}(F_0)(B_0')^{k+l+1}
   \operatorname{lcm}_{0\le r\le l+1}
     \operatorname{den}\!\left(\frac{l!\beta_r}{(l+1-r)!}\right).
\]
The two real-Mellin paths include rigorous tails and isolate a unique
integer after scaling by this denominator. The finite torsion trace
uses no critical value as an input. The two quotient methods use the
same independently verified regulator to divide. The other survey
pairs currently have only the cyclotomic certificate.

\section{Numerical methods and verification}\label{sec:verified}

\paragraph{Rank and real quotient.}
The descent certificates use PARI and eclib's \texttt{mwrank}, both
giving rank bounds $[2,2]$. Those certificates are applied on the
maximal partner for the isogeny rows. For the cyclotomic-bound rows,
two independent finite-reduction tests and two matched nonzero
coefficient calculations supply the point and analytic inputs of
Corollary~\ref{cor:fin}. The twist uses the fundamental discriminant
of $\mathbf Q(\sqrt t)$. At the survey primes, full-basis data or finite
reductions certify $p$-saturation. The root number is $+1$. A rational
twisted modular-symbol evaluation gives $L(E,1)=0$. At good ordinary
CM primes one can also deduce this exact zero by Coates--Wiles from
a rational nontorsion point, using $L(E/K,s)=L(E/\mathbf Q,s)^2$ for the
CM self-twist \cite{CW}. Independent rigorous Mellin enclosures give
$L''(E,1)/2>0$. The verified rational isogenies preserve analytic rank.

For the real test, let
\[
 q_\infty=\frac{L''(E,1)}{2\Omega_E\operatorname{Reg}_\infty}.
\]
We evaluate its numerator on the common point lattice using two
split-Mellin formulas in Arb \cite{Arb}. The streams of Fourier
coefficients are obtained from prime-field point counts and Euler
recurrences, with a separate PARI computation for comparison.
The Mellin series are paired by the functional equation. For example,
$L''(E,1)/2$ equals
$2\sum_{n\ge1}a_nG_1(cn)/n$ where $c=2\pi/\sqrt N$ and
$G_1(x)=\int_1^\infty e^{-xt}\log(t)\,dt/t$.
Using $|a_n|\le2n$ and $G_1(x)\le e^{-x}/x^2$ bounds its discarded
tail by a geometric series. A change of variable gives a second
integral representation with separate quadrature. Periods are
checked by the complete elliptic integral and direct quadrature
on the real cubic. The two regulator enclosures use projective
duplication with a B\'ezout bound on the error and the real theta
series on the same lattice. A candidate real fraction is recorded
only if the intervals isolate one reduced fraction of denominator at
most sixteen. These tests leave the exact rationality of $q_\infty$
and the comparison $q_p=q_\infty$ open.

\paragraph{The cyclotomic coefficient.}
Let $\lambda$ denote the signed modular symbol of the base curve,
$D$ the twist discriminant, and $g=1+p$. At level $n$ take
$Q=p^{n+1}$ and the principal unit exponent $j(a)$ with
$a\equiv\omega(a)g^{j(a)}\pmod Q$, where $\omega(a)$ is its
Teichm\"uller part. In terms of rational projective
cusp paths, sum the twisted symbols with weights
$(1,j(a),\binom{j(a)}2)$. The quadratic twist collects the paths
$b/(|D|Q)$ with $b=a|D|+vQ$ and uses the character factor
$\chi_D(p)^{n+1}\chi_D(b)$. Folding the negative paths gives
half the sum; write $J_n$ for the resulting shifted half-jet
including the factor $\chi_D(p)^{n+1}$. The ordinary coefficient is
\[
 c_2\equiv\frac{2\alpha^{-n-1}}{u c_\infty}
       \bigl((J_n)_2-p\alpha^{-1}(J_{n-1})_2\bigr)\pmod{p^n}.
\]
Here $u$ is the positive differential scale from the twist model to
the minimal model and $c_\infty$ its number of real components.
The lower level is transferred by the sum of its $p$ translates
with exponents $lp^{n-1}$ for $0\le l<p$. The first three transfer
coefficients are $(p,0,0)\bmod p^n$, giving the displayed formula.
At every tested precision the stabilized constant and linear jet
entries vanish. The actual vanishing follows separately from
exact central vanishing and the cyclotomic functional equation.

The second implementation evaluates the analytic logarithmic
moments of the ordinary measure on the residue classes $a+p\mathbf Z_p$.
It uses eclib's own signed Hecke symbol and evaluates each
lift of the coarse mass, without extracting a finite group-ring jet.
It shares the period normalization, calibrated by a nonzero exact
symbol. Dense PARI overconvergent derivatives give another check
whenever their precision and memory permit. Standard PARI checks
all second quotient digits in the main cohort. For the two $d=43$
twists at $p=41$, a 27 GB stack suffices at that precision. At the
third digit those two derivatives hit the stack cap and the finite
and logarithmic paths give the independent comparison.

For the non-maximal targets the two reference calculations use
the maximal partner's cyclotomic measure and the independently
checked real period ratio. Target formal and crystalline heights
are computed directly, on the image lattice and on the bases in
Table~\ref{tab:points}. The degree-prime lattice indices are
checked by exact basis relations and finite reductions. On the
order $-27$ target the independent reproduction additionally
computes the modular symbols on the non-maximal base and its
twist directly at both listed primes.

\paragraph{Ordinary heights and precision.}
We compute the exact rational group law on $X=x_E+b_2/12$,
$Y=y_E+(a_1x_E+a_3)/2$, put $t_0=-X/Y$, and use the kernel trace
formula \eqref{eq:s2} or the exact zero of $s_2$ from symmetry.
Scale the generators into both the formal group and the identity
components at the bad places by a $p$-unit integer $m_0$.
Writing $e_P$ for the square root of the denominator of the
resulting long $x_E$-coordinate, the height through absolute
precision $p^5$ is computed as
\[
 m_0^{-2}\bigl(-2\log_p(t_0/e_P)+s_2t_0^2-5A_0t_0^4/6\bigr),
\]
where the short equation is $Y^2=X^3+A_0X+B_0$. Indeed
$z=t_0+2A_0t_0^5/5+O(t_0^7)$, and
$\log(\sigma(z)/z)=A_0z^4/60+O(z^6)$. The integrality of ordinary
sigma divided by $t_0$ makes the higher terms invisible at this
precision. Polarization and independent crystalline computation
check the height determinant. Set $R_p=\det H/p^2$ and determine
$h=v_p(R_p)$ from both methods. At the nonanomalous primes of the
survey the quotient is
\[
 q_p=\frac{c_2(\ell/p)^2}{(1-\alpha^{-1})^2 R_p}.
\]
Three output digits require $3+h$ input digits when the dividend
has valuation at least $h$. The four rows needing four input
digits in the main cohort are $(d,t,p)=(2,-17,19),(11,-39,37)$,
$(19,-79,5),(43,-11,17)$.

\paragraph{Independent reproduction and limits.}
One verification used standard-library Python and a C99
point-count and modular-symbol implementation. It recomputed $s_2$,
the local invariants, rigorous real intervals, and the cyclotomic
coefficients and heights on thirteen pairs, spanning
eight curves with $d=2,7,11,19$. The independent computations agree
at the required precision on that sample. On two $d=2$ curves the
same verification checked the cancellation in the alternating
anticyclotomic entry modulo $11^5$. A separate exact moment and
height replay reproduced the three cyclotomic-bound pairs, the two
pairs for order $-27$, and the maximal-order control at $p=7$.
Its rigorous real quotient intervals for these four models contain
the corresponding finite Tamagawa product divided by squared torsion.
Published Cremona bases, matched by exact unimodular relations,
identify the non-maximal lattices. The two large-conductor lattices
also pass eclib's global index check, whose height calculation uses
non-interval arithmetic. The exact local saturation and measured
quotients on the displayed lattices are independent of that global
bound. The finiteness applications use the stated coefficient and
rank certificates. Exact primary orders and exact real-to-$p$-adic
quotient equality are outside these numerical conclusions.

\appendix
\section{Rank three}

Perrin--Riou's general leading-term formula gives a height determinant
up to a unit in arbitrary rank under its hypotheses
\cite[Th\'eor\`eme~V.17]{PR}; see also
\cite[Theorem~3.3 and the discussion that follows]{Calonge}.
For a rank-three maximal-order curve with finite primary
Tate--Shafarevich group over \(K\), use the same height conventions as in
Section~\ref{sec:pencil} on a rational Mordell--Weil basis of size three.
Write \(J_{ij}=\tfrac12 h_K^-([\delta]P_i,P_j)\), an alternating
matrix, and put \(j=(J_{23},-J_{13},J_{12})^{\mathsf t}\),
\(u=e(a-b)/2\) and \(v=e(a+b)/2\). In these coordinates the cubic
term, with a common nonzero scalar \(C_3\), is
\[
 F_3(a,b)=C_3\det(uH+vJ/r_0)
         =C_3\left(u^3\det H+\frac{uv^2}{D_K}j^{\mathsf t}Hj\right).
\]
The cubic coefficient on the cyclotomic line gives the normalization
\[
 q_p=\frac{\ell^3[T^3]L_p(E,T)}
          {(1-\alpha^{-1})^2\det H}.
\]

\paragraph{Numerical example.}
Consider \(E_{1254}:y^2=x^3-1254^2x\) with \(K=\mathbf Q(i)\) and
\(s_2=0\). The algebraic and analytic ranks are three. On the full
free lattice the cyclotomic computations give the following residues,
with precision \(p^k\) in each row.
\[
\begin{array}{c r r r r}
\toprule
 p & k & [T^3]L_p(E,T) & \det(H/p) & q_p\bmod p^k\\
\midrule
  5 & 5 & 2401 &  441 & 16\\
 13 & 3 & 1848 & 1591 & 16\\
 17 & 3 & 4179 & 1780 & 16\\
 29 & 2 &  421 &  345 & 16\\
\bottomrule
\end{array}
\]
The cubic coefficients certify order three on the cyclotomic
line at these primes by the augmentation bound. The real calculation
gives the rigorous enclosure
\[
 q_\infty=\frac{L'''(E,1)}{6\Omega_E\operatorname{Reg}_\infty}
 \in [16-7.64\cdot 10^{-15},\,16+7.64\cdot 10^{-15}].
\]
The interval contains the arithmetic candidate
\(\prod_{\ell<\infty}c_\ell/\#E(\mathbf Q)_{\mathrm{tors}}^2=16\).
The residues and the real enclosure are finite-precision comparisons.

\section*{Acknowledgment and source scope}
This work was developed, implemented and reviewed with AI assistance.
The argument uses the original comparisons of Agboola--Howard and
Castella and the normalizations in Banwait and Calonge Fabregat.
Besser's comparison was checked against the original by an independent
review. The specific forms of Rubin, Yager and de Shalit are used
through Agboola--Howard, and Rubin's cyclotomic formulation is used
through Banwait. The Bannai--Kobayashi interpolation is used
through Banwait, and the construction of Katz, Hida--Tilouine and
Hsieh through Castella. The optional valuation comparison uses
Schneider as quoted by Banwait. Perrin--Riou's earlier leading-term
formula provides context for the Gaussian case, and the arithmetic
proof above uses its own augmentation comparison.

\end{document}